\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Modularity and arithmetic products of special cycles over totally real fields},
  pdfauthor={Sihan Chen}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\title[Special cycles over totally real fields]{Modularity and arithmetic products of special cycles over totally real fields}
\author{Sihan Chen}
\email{3565586261@qq.com}

\begin{document}
\begin{abstract}
Let \(F\) be a totally real field with \([F:\mathbb Q]>1\). We prove
an arithmetic product formula on the generic fibres of compact
orthogonal and unitary Shimura varieties.
It includes nonproper intersections and singular Fourier indices.
Under the stated stable-range Hodge-spanning input we also prove smooth
modularity of the full generic-fibre arithmetic series, with Green
currents at all infinite places simultaneously. For the orthogonal
series of genus two in dimension at least five, the Lefschetz
\((1,1)\) theorem supplies this input directly and the arithmetic
modularity extends to smooth projective models over rings of
\(S\)-integers.

The arithmetic modularity argument uses ordinary Chow modularity.
For orthogonal Shimura varieties over totally real fields with one
noncompact real place, we explain how the Hilbert--Siegel automatic
convergence result announced by Fan, Wu and Xia supplies the
convergence input for the modularity theorem of Yuan, S.-W.~Zhang
and W.~Zhang. We give the details for compatible data at all rational
cusps, using Raum's vanishing and dimension estimates and Fan's
algebro-geometric method.
\end{abstract}
\maketitle

\section{Introduction}

Kudla's generating series packages the classes of special cycles of
a fixed codimension on a Shimura variety \cite{Kudla2004}.
The cohomology-valued series are theta series of Kudla and Millson
\cite{KudlaMillson}. This paper studies products and modularity of
arithmetic special cycles. The arithmetic modularity argument uses
ordinary Chow modularity as an input. Over a totally real field,
Yuan, S.-W.~Zhang and W.~Zhang proved higher-codimension Chow
modularity under a convergence hypothesis \cite[Theorem~1.2]{YZZ}.
Haocheng Fan publicly announced Hilbert--Siegel automatic convergence
in his lecture of 30 June 2026, reporting joint work with Peihang Wu
and Jiacheng Xia \cite{FanTalk}. In the single noncompact real-place
case, this supplies the convergence input for the theorem of
Yuan--Zhang--Zhang.

Let \(F\) be totally real and let \(V/F\) be a quadratic space of
dimension \(n+2\), with signature \((n,2)\) at one real place and
positive definite at the others. For a sufficiently small compact
open level \(K\), let \(M_K\) denote its orthogonal Shimura variety.
If \(g\) is the genus, a \(g\)-tuple of special vectors of rank \(b\)
cuts out a cycle of codimension \(b\). We multiply its class by the
\((g-b)\)-th power of the cotautological class. For
\(\varphi\in\mathcal S(V(\mathbb A_{F,f})^g)^K\), write \(Z(T,\varphi)\)
for the resulting class of codimension \(g\), summed with Schwartz
weights and orbit multiplicities over the tuples with Gram matrix
\(T\). We write \(T\succeq0\) when \(T\) is positive semidefinite
at every real embedding.

The following statement records that consequence in the Chow-valued
form used in the arithmetic sections. Section~\ref{sec:cycles} details
the passage from the scalar convergence statement to the common
finite-level Chow-valued form.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<10\baselineskip\newpage\fi
\begin{maintheorem}[Orthogonal Chow modularity via Yuan--Zhang--Zhang]\label{thm:kudla}
For \(1\leq g\leq n\), the series
\[
 \sum_{T\succeq0} Z(T,\varphi)
        \exp\!\left(2\pi i\sum_{\sigma}\operatorname{tr}
                         (T_\sigma Z_\sigma)\right)
\]
is the Fourier expansion of a holomorphic Hilbert--Siegel modular
form of genus \(g\), parallel weight \(1+n/2\), and the finite Weil
transformation law, with coefficients in
\(\operatorname{CH}^g(M_K)_{\mathbb C}\).
For each fixed finite test the form lies in the algebraic tensor
product of the scalar modular-form space at a congruence level with
the Chow group. In particular the Fourier coefficients span a
finite-dimensional space, and the series indexed by \(T\)
converges normally on compact subsets of the Hilbert--Siegel domain.
\end{maintheorem}

The coefficient for one \(T\) includes the finite sum over its adelic
orbits. Normal convergence in Theorem~\ref{thm:kudla} is with respect
to these coefficients. It uses the usual norm on their finite-dimensional
span, with any choice of basis.

\subsection{Convergence and prior work}

For divisors, modularity over \(F\) is due to
Yuan--Zhang--Zhang \cite[Theorem~1.3]{YZZ} and
Bruinier \cite{BruinierHilbert}. In higher codimension,
Zhang's thesis \cite{ZhangThesis} and Yuan--Zhang--Zhang
\cite[\S4.2]{YZZ} give the formal transformation argument. Over \(\mathbb Q\),
Bruinier and Westerholt-Raum established convergence in every genus
\cite{BR,BRcorr}. Kudla and Maeda study the more general setting of
several noncompact real places using Beilinson--Bloch hypotheses
\cite{Kudla,Maeda}. In the single noncompact real-place setting
Maeda records the remaining convergence problem
\cite[Remarks~1.8--1.10]{Maeda}.

He and Xia announced algebraicity of the special-cycle generating
series in 2023 and described a route to convergence through
Sturm-type bounds \cite{XiaOttawa,XiaCMS,XiaMPI}. Raum's work on the
geometric unitary Kudla conjecture provides Hilbert--Jacobi
vanishing estimates in Section~1 and the dimension and algebraicity
argument in Section~3.1. In his second introductory remark, Raum
explains that the vanishing estimates apply in the Hilbert--Siegel
setting and that the dimension argument can be adapted there. He also
identifies convergence as the input needed in order to apply
Yuan--Zhang--Zhang to the orthogonal conjecture \cite{Raum}.
Pollack's automatic convergence theorem includes the rational Siegel
case through the algebra of symmetric matrices \cite[Table~1]{Pollack}.

Fan established automatic convergence in the Siegel case using
formal geometry. His proof uses Hecke invariance of the branch locus
to identify formal and rational function fields and then uses the
Grothendieck--Lefschetz condition to recover holomorphic forms
\cite[Theorems~5.6 and 5.9]{Fan}. In the 30 June 2026 lecture, Fan
explained how the algebro-geometric approach can be combined with
Raum's estimates and announced the Hilbert--Siegel result as joint
work with Wu and Xia \cite[recording, around 39:00]{FanTalk}.

Sections~\ref{sec:families}--\ref{sec:cycles} give a detailed
account of this route in the formulation needed here.
Section~\ref{sec:families} specifies compatible expansions at all
rational cusps and states automatic convergence for this formulation
in Theorem~\ref{thm:auto}. Section~\ref{sec:linearbound} gives the
Hilbert--Siegel version of Raum's coefficient and dimension bounds,
including the finite-level and semidefinite-index details.
Section~\ref{sec:descent} follows Fan's branch-locus argument and
spells out the change-of-level identities for the rationally
labelled families. It then verifies holomorphy by restriction to
products of Hilbert modular domains. Section~\ref{sec:cycles}
applies the fixed-index calculation of Yuan--Zhang--Zhang and
handles the metaplectic weight for the Chow-valued series.

\paragraph{Acknowledgment.}
The author thanks Haocheng Fan for drawing attention to the scope of
the joint announcement with Peihang Wu and Jiacheng Xia and for
clarifying its relation to Martin Raum's estimates and to the earlier
algebro-geometric argument.

\subsection{Arithmetic results}

For \([F:\mathbb Q]>1\), the quadratic space is anisotropic,
so the Shimura varieties in question are projective. The
unitary case considered below is attached to a CM extension
\(E_0/F\) and a Hermitian space of signature \((n,1)\) at the
distinguished real place and positive definite elsewhere.
For the arithmetic Chow groups of the generic fibre, the algebraic
cycle is defined over the model's number field. Its archimedean
part is the Green current at one embedding or the compatible
tuple of Green currents at all infinite places. We use the
normalizations of Garc\'ia--Sankaran and Howard
\cite{GarciaSankaran,Howard}.

The stable-range input used for full arithmetic modularity is
the following algebraicity statement. In a sufficiently large
ambient dimension \(P\), the complex Hodge space \(H^{s,s}\)
of each connected compact quotient of the standard isometry group
is spanned by classes of algebraic cycles. The ranges used are
\(s<(P+1)/3\) for orthogonal groups and \(s\leq P/3\) for
unitary groups. The corresponding results and their endoscopic
inputs are discussed in Section~\ref{sec:arith-core}. Only the
fixed degree \(s=g-1\) on an enlarged Shimura variety is needed.

\begin{maintheorem}[Arithmetic modularity on the generic fibre]\label{thm:arith-all}
Assume the stable-range Hodge-spanning input just stated.
For \(1\leq g\leq n\), the full series of normalized arithmetic
special cycles is smoothly modular on the generic fibre.
For the orthogonal case it has parallel weight \(1+n/2\) and
the finite Weil action. For the unitary case it has scalar weight
\(n+1\) and the arithmetic type of \cite[Theorem~A]{Raum}.
The conclusion holds at one specified embedding on a canonical
component, and on the full canonical model with the Green currents
at all infinite places simultaneously.
\end{maintheorem}

Here smooth modularity means that the coefficients are realized by
a finite sum of fixed arithmetic classes times smooth modular
functions together with a smooth form-valued modular correction.
We make this precise in Section~\ref{sec:arith-core}. The
construction applies to all Fourier indices, including indefinite
indices. For the orthogonal genus-one series, Sankaran established
arithmetic modularity. For higher genus his result gives the
modularity of each fixed Hilbert--Jacobi coefficient
\cite[Theorem~1.1]{Sankaran}. For unitary varieties, Raum's theorem
concerns ordinary Chow classes and Qiu's arithmetic modularity
theorem concerns divisors \cite{Raum,Qiu}.

The arithmetic argument uses the ordinary Chow and curvature series
as inputs. Their common kernel is controlled by harmonic forms.
In the stable range, arithmetic rational equivalence with constant
functions kills the harmonic classes furnished by algebraic cycles.
To pass to the given dimension, we use the technique of adjoining a
definite space and dividing by its theta series, as in
\cite[\S7]{Kudla}. Sections~\ref{sec:arith-embedding} and
\ref{sec:unitary-arithmetic} carry out the arithmetic pullback
and separate the smooth Fourier terms outside the semidefinite
cone before division. Section~\ref{sec:simultaneous-infinity}
treats the common algebraic relations at all embeddings.

Theorem~\ref{thm:arith-products} proves the product formula for
arbitrary Fourier indices in either arithmetic setting. It
extends the proper-intersection formula of Garc\'ia--Sankaran
\cite[Theorem~4.10]{GarciaSankaran} and addresses the
product question raised by Howard \cite[Remark~1.1.2]{Howard}.
The proof uses an auxiliary finite-place test to impose proper
intersection upstairs, then uses a normally convergent
transgression to isolate the desired coefficient after pullback.
It does not require the Hodge-spanning input.
Proposition~\ref{prop:integral-two} treats the orthogonal genus-two
series on smooth projective models over rings of \(S\)-integers.
Here the Lefschetz \((1,1)\) theorem and a calculation with
vertical divisors suffice. Its arithmetic assertion concerns
good models with Green data at infinity. For the integral
ordinary Chow theory over \(\mathbb Q\) see Howard--Madapusi
\cite{HMint}.

\section{Compatible Fourier--Jacobi data}\label{sec:families}

We organize the Fourier--Jacobi expansions at several boundary
components as in the theory of formal Siegel modular forms
\cite[Definition~3.5]{BRformal}. We index the family by the rational
symplectic group to compare levels and rational translations.

Let $F$ be a totally real number field of degree $d$, let $\mathcal O$ be its ring of integers, and let $G=\operatorname{Sp}_{2g}$, where $g\geq2$. Put $\mathcal D=\prod_{\sigma:F\hookrightarrow\mathbb R}\mathfrak H_g$. The pairing on real symmetric matrices is $\langle T,Z\rangle=\sum_\sigma\operatorname{tr}(T_\sigma Z_\sigma)$, and $e(x)=\exp(2\pi ix)$. Write $T\succeq0$ if every $T_\sigma$ is positive semidefinite. For an even integer $k\geq0$ the parallel slash operator is
\[
 (f|_k\gamma)(Z)=\prod_\sigma\det(C_\sigma Z_\sigma+D_\sigma)^{-k}f(\gamma Z),\qquad
 \gamma=\begin{pmatrix} A&B\\C&D\end{pmatrix}.
\]
We shall allow all congruence subgroups of $G(F)$ commensurable with $G(\mathcal O)$, including their rational conjugates. A subgroup of this kind contains a principal congruence subgroup of $G(\mathcal O)$.

Let $P$ be the Siegel parabolic, and write $u(B)=\left(\begin{smallmatrix}1&B\\0&1\end{smallmatrix}\right)$ and $m(A)=\left(\begin{smallmatrix}A&0\\0&A^{-t}\end{smallmatrix}\right)$. For a congruence group $\Gamma$ and $\delta\in G(F)$ put
\[
 \Lambda_\delta=\{B\in\operatorname{Sym}_g(F):u(B)\in\delta^{-1}\Gamma\delta\},\qquad
 \Lambda_\delta^*=\{T:\langle T,B\rangle\in\mathbb Z\ (B\in\Lambda_\delta)\}.
\]
This is a pair of full lattices in $\operatorname{Sym}_g(F\otimes\mathbb R)$. Its elements have bounded denominators for each fixed $\delta$. A formal expansion at $\delta$ is an array
\[
  f_\delta=\sum_{T\in\Lambda_\delta^*,\,T\succeq0}a_\delta(T)e(\langle T,Z\rangle).
\]
Coefficients outside this lattice or cone are set to zero. These symbols multiply by convolution. Indeed, in a lattice of bounded denominators only finitely many semidefinite $T$ have $\sum_\sigma\operatorname{tr}T_\sigma$ bounded. The carrier of a product is a discrete positive monoid. Ordering it by trace and then lexicographically in fixed additive coordinates gives a least exponent for each nonzero series, and the least exponent of a product is the sum of the two least exponents. Thus this ring of expansions is a domain.

Write $h=g-1$ and separate the first symplectic pair, putting
\[
 Z=\begin{pmatrix}u&z\\{}^tz&w\end{pmatrix},\quad
 T=\begin{pmatrix}n&r\\{}^tr&m\end{pmatrix},\quad
 \phi_{\delta,m}(u,z)=\sum_{n,r}a_\delta(T)
  e\!\left(\sum_\sigma(n_\sigma u_\sigma+2r_\sigma{}^tz_\sigma)\right).
\]
Here $u\in\mathfrak H_1^d$, $z\in\prod_\sigma\mathbb C^{1\times h}$ and $m\in\operatorname{Sym}_h(F)$. For $j=\left(\begin{smallmatrix}a&b\\c&d_0\end{smallmatrix}\right)\in\operatorname{SL}_2(F)$, let $\iota(j)$ act on the first symplectic pair and fix the other pairs. Write
\begin{align*}
(\phi|_{k,m}j)(u,z)
={}&\prod_\sigma(c_\sigma u_\sigma+d_{0,\sigma})^{-k}
 e\!\left(-\sum_\sigma\frac{c_\sigma z_\sigma m_\sigma{}^tz_\sigma}{c_\sigma u_\sigma+d_{0,\sigma}}\right)\\
 &\qquad\cdot\phi\!\left(ju,\,z/(cu+d_0)\right).
\end{align*}
The formula follows by applying the Siegel slash action to $\phi(u,z)e(\langle m,w\rangle)$. Products of functions of different indices have the sum of their indices.

\begin{definition}\label{def:family}
Let $A_k(\Gamma)$ consist of families $(f_\delta)_{\delta\in G(F)}$ satisfying the following conditions.
\begin{enumerate}
\item $f_{\gamma\delta}=f_\delta$ for $\gamma\in\Gamma$.
\item For $p=u(B)m(A)\in P(F)$, $f_{\delta p}=f_\delta|_kp$ as formal expansions. Explicitly, this transformation takes a term $a_\delta(T)e(\langle T,Z\rangle)$ to
\[
  \mathrm N_{F/\mathbb Q}(\det A)^k a_\delta(T)e(\langle T,B\rangle)e(\langle {}^tA T A,Z\rangle).
\]
\item For each $m$, the displayed series for $\phi_{\delta,m}$ converges normally on compact subsets of $\mathfrak H_1^d\times(\mathbb C^{1\times h})^d$ to a holomorphic function. For every $j\in\operatorname{SL}_2(F)$ one has $\phi_{\delta\iota(j),m}=\phi_{\delta,m}|_{k,m}j$.
\end{enumerate}
\end{definition}

We state the Hilbert--Siegel automatic convergence result announced
by Fan, Wu and Xia \cite{FanTalk} for the compatible families of
Definition~\ref{def:family} in nonnegative even parallel weights.
Sections~\ref{sec:linearbound} and~\ref{sec:descent} give the proof
using Raum's estimates \cite[Remark~2 and Sections~1 and~3.1]{Raum}
and Fan's branch-locus method \cite[Theorem~5.6]{Fan}.

\begin{theorem}[Hilbert--Siegel automatic convergence]\label{thm:auto}
Let \(g\geq2\), let \(\Gamma\) be a congruence subgroup commensurable
with \(\operatorname{Sp}_{2g}(\mathcal O_F)\), and let \(k\geq0\) be
an even integer. The rational slash expansions give a bijection
from holomorphic Hilbert--Siegel modular forms of parallel weight
\(k\) on \(\Gamma\) to \(A_k(\Gamma)\). Every series in the family
converges normally on the Hilbert--Siegel domain.
\end{theorem}

Normal convergence in the last condition concerns a single $m$. We impose no convergence on the sum over $m$. The elliptic transformations also follow from the parabolic condition. In fact, for $\lambda,\mu\in F^h$, the coordinate substitutions $z\mapsto z+u\lambda+\mu$ are implemented by the block unipotent in the linear part of $P$ and an upper translation. Thus $\phi_{\delta,m}$ is a Hilbert--Jacobi form for the level induced by $\delta^{-1}\Gamma\delta$. Its transformations at every rational elliptic cusp have semidefinite support by condition (3). The formulas include semidefinite $m$ and $m=0$.

Evaluation at $\delta=1$ on $A_k(\Gamma)$ is injective. If $f_\delta=0$, the parabolic condition gives $f_{\delta p}=0$ for every $p\in P(F)$, and the Jacobi condition gives $f_{\delta\iota(j)}=0$ for all $j\in\operatorname{SL}_2(F)$. These subgroups generate $G(F)$ because the Levi contains the permutations of coordinate pairs, and the root subgroups in the Siegel parabolic together with the simple reflection interchanging one coordinate and its dual generate the split symplectic group. This is also the generation statement in \cite[\S4.2, Step~3]{YZZ}.

Convolution defines a product $A_k(\Gamma)A_l(\Gamma)\subset A_{k+l}(\Gamma)$. At fixed positive semidefinite $m$ there are only finitely many decompositions $m=m_1+m_2$ with indices in the relevant fixed lattice and $m_i\succeq0$. The corresponding Jacobi coefficient is the sum of the products of the holomorphic coefficients, which proves condition (3). Write $A(\Gamma)=\bigoplus_{k\geq0,\,2\mid k} A_k(\Gamma)$. Single-cusp injectivity shows that it is a graded domain. Genuine holomorphic modular forms give families by taking all rational slash expansions. We denote this graded subring by $R(\Gamma)$.

Passage to a subgroup preserves these families. Conversely, if a family at a normal finite-index subgroup $H$ is invariant under the left relabelling by $\Gamma/H$, it is a family at $\Gamma$. To recover the support lattice using condition (2), take $u(B)\in\delta^{-1}\Gamma\delta$. Left invariance gives $f_{\delta u(B)}=f_\delta$, so each nonzero coefficient satisfies $e(\langle T,B\rangle)=1$. For $t\in G(F)$, the map $f\mapsto(f_{t\delta})_\delta$ carries families at $\Gamma$ isomorphically onto families at $t^{-1}\Gamma t$. It carries the expansions of a genuine modular form to those of its ordinary slash by $t$.

\section{Finite detection of Fourier coefficients}\label{sec:linearbound}

Raum's Hilbert--Jacobi vanishing estimates and his dimension
argument supply the coefficient bounds for compatible formal
families. Raum pointed out the Hilbert--Siegel application in
\cite[Remark~2]{Raum}. Here we give the details at the fixed
congruence levels and rational labels of Definition~\ref{def:family}.
We use the torsion specializations of \cite[\S2]{RichterRaum}
in the Hilbert--Jacobi setting of \cite[\S\S1.5--1.7]{Raum},
especially his Theorem~1.22.
The semidefinite support inequality gives a trace estimate uniform
in the index and its rank. The unit balancing and the dimension
count follow the method of \cite[\S3.1]{Raum}, with symmetric
Fourier indices giving a single box for all the real embeddings.

For $x\in F$ put $\operatorname{Tr}(x)=\sum_\sigma x_\sigma$.
We use the classical Hilbert modular Hecke bound in the following form. For every fixed congruence subgroup $H\subset\operatorname{SL}_2(\mathcal O)$ there is $c_H$ such that a nonzero holomorphic scalar Hilbert modular form $u$ of parallel positive integral weight $l$ satisfies
\begin{equation}\label{eq:hilbhecke}
 \min_{c_u(n)\ne0}\operatorname{Tr}(n)\leq c_H l.
\end{equation}
The full-group estimate is the Hecke bound in \cite[end of \S1.7, p.~33]{Garrett}, in its equivalent norm and trace formulations in \cite[Prop.~1.5 and Lem.~1.3]{Raum}. For a subgroup, first remove a finite-order multiplier by taking a
power. Then multiply the slash translates over
\(H\backslash\operatorname{SL}_2(\mathcal O)\), including the identity
translate. The product has full level and weight
\([\operatorname{SL}_2(\mathcal O):H]l\) before the multiplier-removing
power is counted. Each factor has nonnegative trace order, so the
trace order of the product is at least the order of the given factor.
Dividing by the exponent of the power proves the claimed bound.
For weight zero a holomorphic form at all cusps is constant on the
projective minimal compactification. With a finite-order multiplier
the same conclusion about its trace order follows by taking a power.

\begin{lemma}\label{lem:torsion}
Fix $F,h$, a positive integer $N$, and a real number $C>0$. Let $\phi(u,z)$ be a nonzero holomorphic Hilbert--Jacobi form with rational symmetric semidefinite index $m$, parallel integral weight $k>0$, modular subgroup containing $H=\operatorname{SL}_2(\mathcal O,N)$ and elliptic periods containing $N\mathcal O^h$. Its expansion, and the expansions at every cusp, have semidefinite matrix support. Suppose that $m$ belongs to a fixed lattice of bounded denominators. Put
\[
 b=\min\{\operatorname{Tr}(n):c_\phi(n,r)\ne0\text{ for some }r\}.
\]
If $0\leq(m_{ii})_\sigma\leq Cb$ for all $i,\sigma$, then $b\leq C'k$, with $C'$ depending only on the fixed data. For $k=0$ the same hypotheses force $b=0$.
\end{lemma}

\begin{proof}
The assertion is immediate for $b=0$. Replacing $z$ by $Nz$ changes the index to $N^2m$, the variables $r$ to $Nr$, and the constant $C$ by a fixed factor. A further fixed integral dilation of $z$ can ensure that the index is integral with respect to the trace pairing and that the needed integral elliptic periods act without a character. We may therefore use the lattice $L=\mathcal O^h$ for the elliptic variables. The subgroup $H$ can be reduced by a fixed level if necessary.

For rational tuples $\alpha,\beta\in F^h$, taking representatives modulo $L$, put
\[
 F_{\alpha,\beta}(u)
 = e\!\left(\sum_\sigma m_\sigma[\alpha_\sigma]u_\sigma\right)
     \phi(u,\alpha u+\beta),\qquad m[v]=v m{}^tv.
\]
An optional factor of absolute value one depending on $(\alpha,\beta)$ does not affect what follows. At a nonzero term its exponent is
\[
 n'_\sigma=n_\sigma+2r_\sigma{}^t\alpha_\sigma+m_\sigma[\alpha_\sigma]\geq0.
\]
The inequality is the quadratic-form inequality for the original positive semidefinite matrix tested on $(1,\alpha_\sigma)$. Thus all torsion specializations are holomorphic at all rational elliptic cusps. Jacobi covariance gives
\begin{equation}\label{eq:torscov}
 F_{\alpha,\beta}|_k\gamma
  =\zeta_{\gamma,\alpha,\beta}\, F_{(\alpha,\beta)\gamma},\qquad \gamma\in H,
\end{equation}
with the pair on the right reduced modulo $L^2$. In this formula $\gamma$ acts on each row pair and the phase is a root of unity. This follows by inserting $z=\alpha u+\beta$ into the slash formula and completing the square, then applying an integral elliptic translation to restore representatives. The surviving constant is the exponential of a rational trace involving $m,\alpha,\beta$, and integral matrix entries. For denominators dividing a fixed integer all such phases have bounded order. This is the torsion-specialization calculation of
\cite[Lemmas~1.16--1.18]{Raum}, with the same formula for a
semidefinite index. Only \(m[\alpha]\) and bilinear pairings with
\(m\) occur. Thus the calculation remains valid when \(m\) has a
radical.

Choose pairwise distinct rational primes $p_1,\ldots,p_h$ unramified in $F$ and prime to $N$. Use the set $S$ of pairs $(\alpha,\beta)$ for which $(p_i\alpha_i,p_i\beta_i)$ is a primitive row over $\mathcal O/p_i\mathcal O$, with $\alpha_i,\beta_i\in p_i^{-1}\mathcal O/\mathcal O$. The group $H$ acts transitively on $S$. Indeed, reduction contains every elementary unipotent over $\prod_i\mathcal O/p_i\mathcal O$ by the Chinese remainder theorem with coefficients in $N\mathcal O$. These elementary matrices generate the product of the special linear groups of degree two over the residue fields, and each such group is transitive on nonzero row pairs. Holomorphy at the cusps is also visible from \eqref{eq:torscov} using the Jacobi expansions at slashed cusps.

Fix a centered parallelotope for the lattice $\mathcal O\subset\mathbb R^d$. For any sufficiently small fixed $\epsilon>0$, for all sufficiently large $p_i$ a proportion at least $\eta>0$ of $S$ has representatives with $|\alpha_{i,\sigma}|\leq\epsilon$ for every $i,\sigma$. To see this, count $\alpha_i$ in a fixed open box about zero in the parallelotope, and take all $\beta_i$ with $p_i\beta_i$ a unit modulo $p_i$. The fraction of allowable $\alpha_i$ is bounded below by elementary lattice point counting, and the fraction of units is at least $(1-1/p_i)^d$. All constants here are independent of $m,k$, and of the primes.

For these pairs, the two-by-two principal minors of the support matrix give $|r_{i,\sigma}|\leq(n_\sigma(m_{ii})_\sigma)^{1/2}$. Therefore all nonzero terms of the specialization have
\[
 \operatorname{Tr}(n')\geq \operatorname{Tr}(n)-2h\epsilon\sqrt{dCb\operatorname{Tr}(n)}
 \geq \tfrac12\operatorname{Tr}(n)\geq\tfrac12b,
\]
on choosing $\epsilon$ in terms of $F,h,C$. The remaining specializations have nonnegative trace order. If no specialization in $S$ is zero, their product is a nonzero Hilbert modular form for $H$, up to a finite-order character by \eqref{eq:torscov}, and its weight is $k|S|$. It has trace order at least $\eta b|S|/2$. By \eqref{eq:hilbhecke} this is at most $c_H k|S|$. If this last bound fails, at least one specialization must vanish identically, and transitivity then forces all the specializations in $S$ to vanish.

As the distinct primes tend to infinity, these primitive torsion pairs are dense in $((F\otimes\mathbb R)/\mathcal O)^{2h}$. Indeed their complement among all the numerator pairs modulo each prime has relative density tending to zero, and the full grids equidistribute in the fixed parallelotopes. At a fixed $u$ the map $(\alpha,\beta)\mapsto \alpha u+\beta$ is a real isomorphism prior to quotienting by periods. A holomorphic function vanishing at every point of these dense sets would be zero. This contradicts the choice of $\phi$ and establishes the required bound.
\end{proof}

\begin{theorem}[Fourier coefficient bound, following Raum]\label{thm:trunc}
For each congruence subgroup $\Gamma$ there are finitely many $\delta_j\in G(\mathcal O)$ and a constant $B_\Gamma$ such that $f\in A_k(\Gamma)$ is determined by the coefficients $a_{\delta_j}(T)$ with
\[
                  0\leq(T_{ii})_\sigma\leq B_\Gamma k\qquad(1\leq i\leq g,\;\sigma:F\hookrightarrow\mathbb R)
\]
for every even $k>0$. Consequently
\begin{equation}\label{eq:dimformal}
 \dim A_k(\Gamma)\ll_{F,g,\Gamma}(1+k)^{d g(g+1)/2}.
\end{equation}
\end{theorem}

\begin{proof}
Take the $\delta_j$ to represent $(\Gamma\cap G(\mathcal O))\backslash G(\mathcal O)$. These finitely many components have a common principal congruence level and a common bound for denominators. If $f\ne0$, its standard cusp component is nonzero. Among the nonzero Jacobi coefficients $\phi_{\delta_j,m}$ of all these components minimize lexicographically the list of the $h$ numbers $\mathrm N_{F/\mathbb Q}(m_{ii})$ sorted in \emph{decreasing} order. This minimum exists since all these nonnegative numbers have bounded denominators. Set $\nu=\max_i\mathrm N(m_{ii})^{1/d}$. For each $i$ with $m_{ii}\ne0$, the logarithmic form of Dirichlet's unit theorem gives a unit $v_i\in\mathcal O^\times$ with
\[
  (v_i^2m_{ii})_\sigma\ll_F \mathrm N(m_{ii})^{1/d}\leq\nu
  \quad\hbox{at every }\sigma.
\]
A zero diagonal entry remains zero. Simultaneously changing the last $h$ coordinates by these units, using condition (2), preserves the sorted list, permutes the finite set of cosets, and replaces $m$ by its balanced representative. A nonzero Jacobi coefficient at this representative remains nonzero, since the change in $n,r$ is invertible. We use this component from now on.

For every $T=\left(\begin{smallmatrix}n&r\\{}^tr&m\end{smallmatrix}\right)$ with $a_{\delta_j}(T)\ne0$, one has $\mathrm N(n)\geq\nu^d$. Otherwise interchange the first coordinate and a coordinate realizing the maximum in $m$. The new last $h$ diagonal norms have a strictly smaller decreasing list, but the corresponding coefficient at an integral component is still nonzero. This contradicts minimality. Therefore $b=\min\operatorname{Tr}(n)$ on this nonzero Jacobi coefficient satisfies $b\geq d\nu$ by the arithmetic--geometric mean inequality. The diagonals of $m$ are consequently bounded in every embedding by a fixed multiple of $b$. Lemma~\ref{lem:torsion} now gives $b\ll_{F,g,\Gamma} k$. Take $n,r$ attaining $b$, which exist since a bounded trace admits finitely many semidefinite indices for fixed $m$. Each $n_\sigma\leq b$, and the balanced $m_{ii,\sigma}$ obey the same bound up to a constant. This gives the claimed nonzero coefficient in the box.

Semidefiniteness gives $|(T_{ij})_\sigma|^2\leq(T_{ii})_\sigma(T_{jj})_\sigma$. Hence the box contains $O((1+k)^{d g(g+1)/2})$ points of the fixed Fourier lattice. Injecting $A_k(\Gamma)$ into the coefficient arrays in this box proves \eqref{eq:dimformal}. For $k=0$ the same argument and the zero-weight part of Lemma~\ref{lem:torsion} yield the bound with a constant-size box.
\end{proof}

\section{Hecke descent and holomorphy}\label{sec:descent}

Following Raum \cite[\S3.1]{Raum}, we use the dimension bound to obtain
an algebraic extension. We establish equality of function fields
using Fan's proof for Siegel modular varieties \cite[Theorem~5.6]{Fan},
as in the Hilbert--Siegel approach reported by Fan, Wu and Xia
\cite{FanTalk}. We write out the level-change identities for the
compatible families and use products of Hilbert modular domains
to check holomorphy of the resulting meromorphic sections.

\subsection{The finite extension and its behavior under level change}

Let $G=\operatorname{Sp}_{2g}(F)$ with $g\geq2$, let
$\mathcal D=\prod_{\sigma:F\hookrightarrow\mathbb R}\mathfrak H_g$,
and set $e=[F:\mathbb Q]g(g+1)/2$. For a neat congruence subgroup
$\Gamma$ write $X_\Gamma=\Gamma\backslash\mathcal D$. Let
$R(\Gamma)\subset A(\Gamma)$ be the graded rings of classical forms and
of the compatible formal families defined above, using nonnegative even
parallel weights. Their fields of homogeneous fractions of degree zero
are denoted by $K_\Gamma$ and $L_\Gamma$, respectively.

We recall the functorial properties of these rings used below.
Evaluation at the identity component of a family is injective, and
each component is a subring of the domain of formal Fourier series with
totally positive semidefinite support and bounded denominators. Thus
$A(\Gamma)$ is a domain. Decreasing the level includes both graded rings.
If $H\triangleleft\Gamma$ has finite index and $D=\Gamma/H$, then
left reindexing the families gives
\[
                A(H)^D=A(\Gamma).
\]
Indeed, the extra equalities on a $D$-invariant family are precisely left
$\Gamma$-invariance of its indices. The transformation laws on the right
are unchanged. The smaller period lattice required at the larger level
follows from the right translation law and left $\Gamma$-invariance.
The classical rings satisfy the same identity. For $t\in G$,
left reindexing identifies the rings of level $\Gamma$ with those of
level $t\Gamma t^{-1}$, compatibly with the classical slash maps
and with pullback to finer levels. These statements use all rational
translates in a family.

The Baily--Borel compactification \(X_\Gamma^*\) is normal and
projective \cite{BB},
and a sufficiently divisible positive power of its parallel weight
automorphic line bundle is ample. Its section ring in sufficiently
divisible weights is the corresponding Veronese subring of $R(\Gamma)$.
In particular $K_\Gamma=\mathbb C(X_\Gamma)$, and for a fixed
sufficiently divisible integer $l>0$ there is a constant $c_\Gamma>0$
such that
\[
        \dim R_{lj}(\Gamma)\sim c_\Gamma(lj)^e
                      \qquad(j\longrightarrow\infty).
\]

\begin{proposition}\label{prop:formal-field-equality}
For each neat congruence level $\Gamma$ one has
$L_\Gamma=K_\Gamma$.
\end{proposition}

\begin{proof}
The coefficient estimate above gives
$\dim A_k(\Gamma)\leq C_\Gamma(k+1)^e$.
If $u_1,\ldots,u_q\in L_\Gamma$ are linearly independent over
$K_\Gamma$, use a common homogeneous denominator $b\ne0$ such that
$bu_i\in A_s(\Gamma)$ for all $i$, with $s=\deg b$.
For each sufficiently large multiple $k$ of $l$ the map
\[
  R_k(\Gamma)^q\longrightarrow A_{k+s}(\Gamma),\qquad
  (a_i)\longmapsto\sum_i a_i b u_i
\]
is injective. Indeed, division of a relation by $b$ and by any nonzero
element of $R_k(\Gamma)$ gives a $K_\Gamma$-linear relation among the
$u_i$. Taking $k$ to infinity yields $q\,c_\Gamma\leq C_\Gamma$.
This proves that $L_\Gamma/K_\Gamma$ is a finite field extension.

Suppose first that $H\triangleleft\Gamma$ is a finite-index congruence
subgroup. The deck group $D=\Gamma/H$ acts faithfully on $K_H$,
since $X_H\to X_\Gamma$ is a connected Galois cover with group $D$.
Neatness ensures that the action on the symmetric domain is effective.
One has $L_H^D=L_\Gamma$. To see this, express a fixed fraction as
$u=a/b$ with homogeneous numerator and denominator of the same weight.
Then $N(b)=\prod_{\gamma\in D}\gamma b$ is invariant and
$uN(b)\in A(H)^D$, of the same weight as $N(b)$.
The invariant-ring identity proves the claim.
Artin's fixed-field theorem gives $[L_H:L_\Gamma]=|D|$. Moreover every
element of $D$ acts on the subfield $L_\Gamma K_H$ fixing $L_\Gamma$,
and its restriction to $K_H$ is faithful. Thus
\[
 |D|\leq[L_\Gamma K_H:L_\Gamma]\leq[K_H:K_\Gamma]=|D|.
\]
It follows that multiplication induces an isomorphism of fields
\begin{equation}\label{eq:normal-level-base-change}
          L_\Gamma\otimes_{K_\Gamma} K_H
                        \;\xrightarrow{\ \sim\ }\; L_H.
\end{equation}

For any finite-index congruence subgroup $\Gamma_0\subset\Gamma$, take
the normal core $H$ of $\Gamma_0$ in $\Gamma$. Its congruence property
follows by intersecting finitely many conjugates of open compact
subgroups at the finite places. Take invariants in \eqref{eq:normal-level-base-change} under
$\Gamma_0/H$. This group acts through the $K_H$ factor on the left,
so the resulting isomorphism is
\begin{equation}\label{eq:level-base-change}
          L_\Gamma\otimes_{K_\Gamma} K_{\Gamma_0}
                        \;\xrightarrow{\ \sim\ }\; L_{\Gamma_0}.
\end{equation}
In particular the degree of the extension is preserved by
each of the two finite level maps of a Hecke correspondence.
The tensor products in these identities are fields.

Normalize $X_\Gamma$ in $L_\Gamma$ and denote the resulting finite
map by $p_\Gamma:Y_\Gamma\to X_\Gamma$. All varieties here are over
$\mathbb C$. By \eqref{eq:level-base-change} its pullback to the finite \'etale cover
$X_{\Gamma_0}$ is $p_{\Gamma_0}$. Indeed the base change is normal
by invariance of normality under \'etale morphisms, and its generic
algebra is the field $L_{\Gamma_0}$. It is consequently the integral
closure in that field. If $E_\Gamma\subset X_\Gamma$ is the branch
locus, its inverse image in $X_{\Gamma_0}$ is $E_{\Gamma_0}$ by
faithfully flat \'etale base change. Conjugation by $t\in G$ also
identifies the two branch loci at the conjugate levels by the
reindexing isomorphism. Apply the base-change identity to
\(\Gamma'=\Gamma\cap t^{-1}\Gamma t\) using its two maps to
\(X_\Gamma\), given upstairs by \(Z\mapsto Z\) and \(Z\mapsto tZ\).
For the second map use the reindexing isomorphism at
\(t\Gamma' t^{-1}\). The inverse images of \(E_\Gamma\)
under both maps equal \(E_{\Gamma'}\). After lifting to
\(\mathcal D\), this proves that its inverse image is \(G\)-invariant. It is a proper closed
analytic subset since the extension is separable in characteristic
zero. Weak approximation for the split symplectic group makes $G$
dense in $\prod_\sigma\operatorname{Sp}_{2g}(\mathbb R)$, which is
transitive on $\mathcal D$. Hence $E_\Gamma$ is empty. This
branch-locus argument is the one used for Siegel modular varieties
by Fan \cite[Theorem~5.6]{Fan}. The congruence argument below
follows the same proof.

The variety $Y_\Gamma$ is connected. Since $\mathcal D$ is simply
connected, the finite \'etale cover $p_\Gamma$ corresponds to a
finite-index subgroup $\Delta\subset\Gamma$. It is a congruence subgroup.
In fact $\Delta\cap\operatorname{Sp}_{2g}(\mathcal O_F)$ has finite
index in $\operatorname{Sp}_{2g}(\mathcal O_F)$ and the congruence
subgroup theorem of Bass, Milnor and Serre applies because $g\geq2$
and $F$ has a real place \cite[Sections~12--14]{BMS}. This use of the
theorem is for the linear symplectic group at integral weight. By
Riemann existence, $Y_\Gamma$ is isomorphic over $X_\Gamma$ to
$X_\Delta$, giving a $K_\Gamma$-embedding $L_\Gamma\hookrightarrow
K_\Delta$. But by \eqref{eq:level-base-change} the tensor product
$L_\Gamma\otimes_{K_\Gamma}K_\Delta$ is a field. The $K_\Delta$-algebra
map from this field to $K_\Delta$ induced by the embedding is
injective, forcing its degree $[L_\Gamma:K_\Gamma]$ to be $1$.
\end{proof}

At any sufficiently small congruence level there is a nonzero
classical form \(\theta_2\) of weight two. For example, take the
fourth power of the genus-\(g\) theta series of a totally positive
quadratic line, with the characteristic function of a lattice as
finite test. The constant term is nonzero, and the fourth power
has even weight and trivial multiplier at a sufficiently small
level. Refine the level to one where \(\theta_2\) is defined.
If \(f\in A_k(\Gamma)\), then \(f/\theta_2^{k/2}\) is an
element of the formal function field at the refined level. By
Proposition~\ref{prop:formal-field-equality} write this quotient
as \(U/V\) with \(U,V\) classical forms of the same weight and
\(V\ne0\). It follows that \(f\) is the formal family of the
meromorphic section \(U\theta_2^{k/2}/V\), in the sense that
clearing the denominator gives the equality of arrays at every
rational cusp.

\subsection{Restriction to products of Hilbert modular domains}\label{sec:diagonal}

The use of a family of test subdomains to detect poles appears
in \cite[Proposition~3.14 and \S3.5]{Raum} in the unitary setting
and in \cite[\S\S6--7]{AIP} in genus two. The correction
\cite{BRcorr} also uses specialization to pass from a formal
identity to a holomorphic expansion. In the present formulation
the test subdomain is a product of genus-one Hilbert domains.
Finite-dimensional interpolation shows that the specialized
expansion is holomorphic on this product.

Write \(d=[F:\mathbb Q]\), \(D=\prod_{\sigma:F\hookrightarrow\mathbb R}\mathfrak H_g\),
\(D_1=\prod_\sigma\mathfrak H_1\), and \(G_\infty=\prod_\sigma\mathrm{Sp}_{2g}(\mathbb R)\).
Let \(\iota:D_1^g\longrightarrow D\) be diagonal in the matrix coordinates at each place.
For \(t\in\mathrm{Sp}_{2g}(F)\), use the corresponding rational translate of the cusp
and the coordinates transported by \(t\). A choice of metaplectic lift only multiplies
the local trivialization by a nowhere-vanishing factor.

\paragraph{Diagonal specialization.}
Suppose a scalar formal expansion at this cusp has coefficients \(a(T)\) supported
on totally positive semidefinite \(T\) in a fixed fractional lattice of
\(\mathrm{Sym}_g(F)\). For fixed diagonal entries \(\nu_1,\ldots,\nu_g\),
every off-diagonal entry satisfies
\(\lvert \sigma(T_{ij})\rvert^2\leq \sigma(\nu_i)\sigma(\nu_j)\) at every \(\sigma\).
The Minkowski embedding of a fractional ideal is discrete. Thus the coefficient
\[
 b(\nu_1,\ldots,\nu_g)
   =\sum_{\operatorname{diag}T=(\nu_1,\ldots,\nu_g)}a(T)
\]
is a finite sum. This specialization respects products of formal expansions because at each prescribed total diagonal there are only finitely many decompositions
into two totally semidefinite indices in the respective fixed fractional lattices.

Suppose, in each matrix position \(i\), the Fourier--Jacobi coefficients with the
other \(g-1\) positions fixed form holomorphic Jacobi forms of the given weight
and common congruence level at this cusp. This means that the embedded genus-one
group acts at a level and with a multiplier independent of the index. At a given cusp the intersection of the embedded genus-one
group in the \(i\)-th position with the conjugated level contains
a principal congruence subgroup. This subgroup works for every
index: permute the coordinates by an element of the rational
Siegel Levi and use the Jacobi condition in the first position.
With all \(\nu_j\) for \(j\ne i\) fixed, the possible \((g-1)\)-by-\((g-1)\) principal blocks \(m\) with that
diagonal are finite by the same argument. The \(i\)-th slice of the array \(b\)
is therefore the Fourier expansion of \(\sum_m\phi_m(u,0)\). Each summand is a
holomorphic Hilbert modular form in \(u\in D_1\) because the embedded genus-one group preserves \(z=0\), its index-dependent exponential factor there is \(1\),
and holomorphy at cusps follows from that of the Jacobi coefficient.
In particular all such slices belong to a single finite-dimensional space
\(M_i\) of Fourier-coefficient sequences, for this \(t,i\).

The following finite-dimensional observation gives joint holomorphy. For each
\(i\), choose a finite set \(S_i\) of indices on which evaluations form a basis of \(M_i^*\), using injectivity of the Fourier expansion. Let
\(e_{i,s}\) be the dual interpolation basis in \(M_i\). Applying coordinate
interpolation in the \(g\) variables successively yields
\[
 b(\nu_1,\ldots,\nu_g)
 =\sum_{(s_1,\ldots,s_g)\in\prod_i S_i}
     b(s_1,\ldots,s_g)\prod_{i=1}^g e_{i,s_i}(\nu_i).
\]
If some \(M_i=0\), the array is zero. Thus the specialized formal expansion
is the Fourier expansion of a holomorphic form \(B_t\) on all of \(D_1^g\).

For the special-cycle application there is also a direct verification. A fixed
finite Schwartz function, and each of its finite Weil translates, is a finite
sum of pure tensors in the \(g\) vector coordinates. After replacing the
orthogonal level by a finite-index subgroup fixing the individual factors,
the coefficientwise product formula of Yuan--Zhang--Zhang, Theorem~1.1,
identifies the diagonal specialization with a sum of products of \(g\)
divisor generating series. Their Theorem~1.3 gives holomorphy in each
factor. Each divisor series takes values in a finite-dimensional space of
divisor classes. Indeed its evaluations by all linear functionals are
modular of the same weight and level, and finitely many Fourier evaluations
separate this modular-form space. The Chow product and any prescribed linear
functional therefore preserve holomorphy of this finite tensor of forms.
The equality descends back to the original orthogonal level by finite
push-pull with rational coefficients.

\paragraph{Pole detection.}
Suppose a meromorphic modular section \(f=U/V\), where \(U,V\) are holomorphic
modular sections and \(V\ne0\), has the prescribed formal expansions, meaning that for every \(t\in\mathrm{Sp}_{2g}(F)\) the identity \(V_t\widehat f_t=U_t\) holds
in the Fourier expansions at the transported maximal cusp, with the appropriate
weights on the slashed sections. Diagonal specialization gives
\[
 (U|t)\circ\iota=\big((V|t)\circ\iota\big)\,B_t
 \quad\text{on }D_1^g .
\]
Indeed, the two sides are holomorphic with the same Fourier expansion. Fourier uniqueness and analytic continuation identify them on the connected
domain. In particular a leaf on which the denominator is not identically
zero carries a holomorphic extension of the restriction of \(f\).

Assume there is a polar divisor. Work upstairs on \(D\). At a general smooth
point \(p\) of an irreducible polar component choose a ball and a holomorphic
local equation \(w=0\) there. Shrinking the ball, in local trivializations
\(U=w^a u\) and \(V=w^b v\), where \(b>a\geq0\) and \(u,v\) are units.
There is a real translate \(t_0\iota(D_1^g)\) through \(p\) transverse to
\(w=0\). To see this, first move the standard base point to \(p\). Its
isotropy is a conjugate of \(\prod_\sigma U(g)\), and the tangent space
there identifies with \(\bigoplus_\sigma\mathrm{Sym}_g(\mathbb C)\).
In each factor the unitary translates of the diagonal tangent space span
\(\mathrm{Sym}_g(\mathbb C)\) because their rank-one matrices span it by polarization. The tangent to a product leaf contains tangent vectors
supported at an individual place. Some translate therefore has a tangent
vector on which \(dw_p\ne0\).

Transversality persists for all \(t\) in a real open neighborhood of \(t_0\).
More explicitly, vary one complex parameter in the chosen leaf in a direction
where \(d(w\circ t_0\iota)\ne0\). The two real derivatives of the real and
imaginary parts in this parameter form an invertible matrix. The real
implicit function theorem supplies, for every nearby \(t\), a nearby zero
of \(w\circ t\iota\) with nonzero derivative. Weak approximation for the
rational group \(\mathrm{Sp}_{2g}\) over \(F\) gives an element of
\(\mathrm{Sp}_{2g}(F)\) in that neighborhood (one may use the rational
big cell and weak approximation for \(F\)). On this rational leaf \(V\)
is not identically zero and \(U/V\) has a genuine pole of order \(b-a\)
in the transverse parameter. This contradicts the holomorphic identity above.
There are therefore no polar divisors. The domain is smooth, so \(f\) is
holomorphic there. The Koecher principle in genus \(g\geq2\) then gives
holomorphy as a modular form at its rational boundary components.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:auto}]
For neat $\Gamma$, Proposition~\ref{prop:formal-field-equality} supplies a meromorphic section written as \(U/V\) whose cleared Fourier identities hold in the ring of families. The preceding pole test makes it holomorphic, and Koecher's
principle supplies the usual cusp condition. At each rational
cusp multiplication by the nonzero expansion of \(V\) now takes
the expansion of this section and the given family to the same
array. Cancellation identifies them. For arbitrary \(\Gamma\),
use a normal neat congruence subgroup small enough also to
admit the weight-two theta series used above. Its Fourier
expansions satisfy the prescribed left invariance. Uniqueness
of the standard Fourier expansion gives \(\Gamma\)-invariance
of the descended form and injectivity of the map to families.
For normal convergence, choose an imaginary point \(Y_0\)
strictly below every imaginary part in a given compact set,
in the positive-definite order. Fourier inversion on the compact
translation torus at \(Y_0\) bounds
\(\lvert a_\delta(T)\rvert\exp(-2\pi\langle T,Y_0\rangle)\)
uniformly in \(T\). The strict positivity of \(Y-Y_0\) uniformly
on the compact set then gives exponential decay in
\(\sum_\sigma\operatorname{tr} T_\sigma\).
The number of semidefinite lattice points with bounded
trace grows at most polynomially. This proves the asserted
normal convergence at every cusp.
\end{proof}

\section{Application to orthogonal Chow classes}\label{sec:cycles}

Theorem~\ref{thm:kudla} applies Hilbert--Siegel automatic convergence
to the higher-codimension modularity theorem of Yuan--Zhang--Zhang
\cite[Theorem~1.2]{YZZ}, along the route indicated by Raum
\cite[Remark~2]{Raum} and with the convergence result announced by
Fan, Wu and Xia \cite{FanTalk}. We use the fixed-index calculation
of Yuan--Zhang--Zhang \cite[\S4.2]{YZZ} to verify the cusp
compatibilities and explain how the scalar statements give a form
with coefficients in the Chow group.

Let $(V,(\ ,\ ))$ be a quadratic space of dimension $n+2$ over $F$, with signature $(n,2)$ at one real place and positive definite at all the other real places. Put $Q(v)=(v,v)/2$. Let $M_K$ be the orthogonal Shimura variety for $\operatorname{Res}_{F/\mathbb Q}\operatorname{GSpin}(V)$ and a sufficiently small compact open level $K$, with the notation for cycles in \cite[\S1--2]{YZZ}. Let $1\leq g\leq n$ and let $\varphi\in\mathcal S(V(\mathbb A_{F,f})^g)^K$. The $T$-th Fourier coefficient $Z(T,\varphi)$ is the finite weighted sum of the classes indexed by admissible tuples $x$ with $T=((x_i,x_j)/2)_{ij}$. A tuple spanning a positive definite subspace of dimension $b$ contributes its special cycle of codimension $b$ times the $(g-b)$-th power of the cotautological class. We use complex coefficients in the Chow groups. The formal series is
\[
    Z_\varphi(Z)=\sum_{T\succeq0} Z(T,\varphi)e(\langle T,Z\rangle).
\]
The finite Schwartz function bounds the denominators of $T$. For $g=1$ all scalar evaluations of this series are genuine Hilbert modular forms by \cite[Theorem~1.3]{YZZ}.

\begin{proposition}\label{prop:cyclefamily}
Fix $\ell\in\operatorname{CH}^g(M_K)_\mathbb C^*$. The Fourier expansions attached to $\ell Z_\varphi$ and its finite Weil translates satisfy the parabolic and the holomorphic genus-one Jacobi compatibilities of Definition~\ref{def:family}, with metaplectic slash operators of parallel weight $\kappa=(n+2)/2$.
\end{proposition}

\begin{proof}
Use the splitting of the adelic metaplectic cover over $G(F)$. For a lift $\widetilde\delta_\infty$ of the infinite component choose the compatible finite lift $\widetilde\delta_f$ of $\delta\in G(F)$, and prescribe the cusp expansion
\[
    z_{\widetilde\delta_\infty}=\ell Z_{\omega(\widetilde\delta_f^{-1})\varphi}.
\]
This convention corresponds to the right slash on the infinite component. The finite Weil action commutes with the orthogonal level action. Changing representatives in the adelic splitting gives exactly the central weight character, so products of total even integral weight used below are unambiguous. For a rational Siegel unipotent, the finite and infinite additive characters are inverse on $F$. In its Levi, a change of basis of the tuple preserves its span and changes its Gram matrix by congruence. These are precisely the termwise verifications in \cite[\S4.2, Step~1]{YZZ}. We spell out the remaining verification at a \emph{fixed} Jacobi index, since the convergence of the entire series is the question at issue.

First replace $\varphi$ by any one of its finite Weil translates, again denoted by $\varphi$. Fix $m\in\operatorname{Sym}_h(F)$ with $h=g-1$. In the formula of \cite[\S4.2, Step~2]{YZZ} write the tuple as $(x,y)$ with $h$ entries in $y$ and impose $T(y)=m$. Only finitely many $K$-orbits of admissible $y$ occur. Here are details of this finiteness. An admissible tuple spanning a positive definite subspace has $\ker(y)=\ker(m)$ over $F$ and the same relations after scalar extension. Discard dependent coordinates using this fixed kernel. The remaining tuple is an isometric embedding of a fixed nondegenerate $F$-space of dimension $b=\operatorname{rank}m$ at the finite adeles. The analogous embedding variety is closed in the affine tuple space, being specified by the Gram equations with nonsingular Gram matrix. Its intersection with the compact support projected from $\varphi$ is compact. To verify that each $K$-orbit is relatively open, use Witt extension and smoothness of the orthogonal orbit map at each finite place. Away from finitely many places the lattices, the ambient form and the fixed Gram matrix are unimodular, so integral embeddings split off a unimodular summand and are conjugate under the integral orthogonal group by integral Witt extension. The orthogonal complement has positive rank and at good odd places admits a reflection in a vector of unit norm, allowing the extending isometry to have determinant one. Integral spin similitudes surject onto the integral special orthogonal group at those places (the kernel is $\mathbb G_m$ and $\operatorname{Pic}(\mathcal O_v)=0$). These statements also prove openness in the restricted product topology. Compactness gives finiteness. Admissibility here amounts to belonging to the rational isometry orbit described in \cite[Lemma~2.1]{YZZ}. When local embeddings exist, that lemma and Witt extension identify all these choices with the indicated orbit. For $m=0$ admissibility forces $y=0$.

For each such $y$ use \cite[Lemma~2.1]{YZZ} to transport its span to a totally positive definite rational subspace $W\subset V$, with $y$ represented by $(y_i)\in W(F)^h$. Write $V=W^\perp\oplus W$. Denote by $i_y$ the proper map from the associated orthogonal Shimura subvariety to $M_K$, and by $l_y$ the cotautological class on the subvariety. After the transport, the function $x\mapsto\varphi(x,y)$ on the finite adeles of this direct sum is a finite sum of functions $\psi_\perp\otimes\psi_W$. This follows from local constancy and compact support, by decomposing the support into finitely many cosets of a product lattice. The stabilizer of $y$ in the orthogonal level fixes $W$ pointwise, so one can take the $\psi_\perp$ invariant under that stabilizer by finite averaging. Alternatively one can pass to a finer common level and use finite pushforward.

In the fixed $m$ coefficient the contribution from such a product, with the orbit multiplicity of \cite[\S4.2]{YZZ}, is
\begin{equation}\label{eq:jacfactor}
 \ell\!\left((i_y)_*\big(l_y^{h-b} Z^{W^\perp}_{\psi_\perp}(u)\big)\right)
 \,\sum_{v\in W(F)}\psi_W(v)
 e\!\left(\sum_\sigma\left[ Q(v)_\sigma u_\sigma+
                  \sum_{j=1}^{h}(v,y_j)_\sigma z_{j,\sigma}\right]\right).
\end{equation}
The first factor is the genus-one divisor series on $W^\perp$ evaluated by the displayed linear functional. The second is a positive definite Jacobi theta series, with Jacobi index $m$. The identity holds coefficient by coefficient. Indeed, the Chow class of $(x,y)$ is the pushforward of the class cut out by the $W^\perp$ component of $x$, with the excess cotautological power from the dependent coordinates. The component $v$ in $W$ contributes $Q(v)$ to $T_{11}$ and $(v,y_j)/2$ to $T_{1,j+1}$. This is the fixed-$y$ decomposition of \cite[\S4.2, Step~2]{YZZ}, retaining the upper-left quadratic term $Q(v)$ in the theta factor. If the perpendicular component is zero the genus-one coefficient is itself the cotautological class, giving the same identity.

For $g\leq n$ we have $n-b\geq1$, so \cite[Theorem~1.3]{YZZ} applies to the first factor including its infinite and finite Weil transformation laws. The second factor converges normally on compact subsets by Gaussian decay on its positive definite lattice. Completing the square and Poisson summation give its Jacobi slash law. The finite Fourier transform on the first vector coordinate in $V=W^\perp\oplus W$ is the product of the two partial Fourier transforms with the self-dual measures, and the weights in \eqref{eq:jacfactor} add to $(n+2-b)/2+b/2=\kappa$. Hence the transformation under inversion on the first symplectic pair gives the fixed-$m$ coefficient for the corresponding finite Weil translate, exactly as in \cite[\S4.2, Step~2]{YZZ}. Together with translations and the first-coordinate Levi, this gives the slash law under $\iota(\operatorname{SL}_2(F))$. On a compact set of \((u,z)\), the positive form on \(W\) bounds
the exponential by \(C\exp(-c\|v\|^2+c'\|v\|)\) on the fixed
Minkowski lattice. Combined with normal convergence of the
divisor series, this proves normal convergence at fixed \(m\).
The transformations under inversion compare the two finite sums
of products at that same \(m\) for the old test and its Weil
translate. In particular the argument establishes the Jacobi
condition separately at every rational label.
\end{proof}

\begin{proof}[Derivation of Theorem~\ref{thm:kudla}]
The genus-one case is \cite[Theorem~1.3]{YZZ}. Fix $g\geq2$ and a scalar functional $\ell$. Write $z$ for the family in Proposition~\ref{prop:cyclefamily}. Let $\vartheta$ be the genuine genus-$g$ holomorphic theta series of a totally positive definite one-dimensional $F$-space, with a finite lattice characteristic function taking value one at the origin. It has weight $1/2$ and is nonzero by its constant term. Choose a nonnegative integer $s$ with $n+2+s\equiv0\pmod4$. Then $z^4$ and $z\vartheta^s$ have even integral weights. They are ordinary scalar families on a fixed sufficiently deep congruence subgroup. Take a sufficiently small finite open compact on which the
local covers split and the indicated Schwartz vectors are fixed.
For a rational element of the resulting congruence subgroup,
its finite lift can be taken in this stabilizer. Any change of
lift cancels in an even integral-weight product. Thus the
left-invariance condition holds for both families. At each fixed
Jacobi index the product is the finite convolution described
in Section~\ref{sec:families}. The remaining compatibilities
follow by multiplying the slash laws of the factors. The
level depends only on \(\varphi\) and the theta test.

By the automatic convergence theorem the two families are the complete cusp expansions of true holomorphic modular forms $H$ and $U$, respectively. Set $F_\ell=U/\vartheta^s$. It is a meromorphic modular section of the prescribed weight. The true holomorphic sections $U^4$ and $H\vartheta^{4s}$ agree, since their Fourier expansions agree at the standard cusp. Consequently $F_\ell^4=H$ and $F_\ell$ has no poles. At every rational label the Fourier expansions of $F_\ell\vartheta^s$ and $z\vartheta^s$ are equal. The corresponding expansion of $\vartheta$ is nonzero, so cancellation in the formal Fourier ring recovers the prescribed expansion of $F_\ell$. The rationally labelled expansions recover the finite Weil transformation
law of \cite[Theorem~1.2]{YZZ}. The Fourier series of a genuine
holomorphic Hilbert--Siegel modular form converges normally on
compact subsets of $\mathcal D$.

Finally take the space $M$ of forms at this common level, weight and scalar multiplier. It is finite dimensional. Fourier coefficients at the standard cusp separate \(M\).
Choose indices \(T_1,\ldots,T_q\) whose coefficient functionals
give a basis of \(M^*\), and let \(e_1,\ldots,e_q\) be the
corresponding dual basis. The form for \(\ell\) is
\(\sum_i\ell(Z(T_i,\varphi))e_i\). For each \(T\), the difference
between \(Z(T,\varphi)\) and the \(T\)-th coefficient of this
tensor has zero value against every algebraic functional.
The algebraic dual separates the Chow group, so we obtain
\[
       Z_\varphi=\sum_i e_i\otimes Z(T_i,\varphi)
       \quad\hbox{in }M\otimes_\mathbb C\operatorname{CH}^g(M_K)_\mathbb C.
\]
This proves Theorem~\ref{thm:kudla}. In particular the compact
convergence estimate is an ordinary Fourier estimate with
values in the finite-dimensional span of
\(Z(T_1,\varphi),\ldots,Z(T_q,\varphi)\). For a finite tuple of Schwartz components in the usual lattice Weil representation the same identities combine equivariantly to give the vector-valued statement.
\end{proof}

\section{Arithmetic coefficients and curvature}
\label{sec:arith-core}

Let \(X/E\) be a smooth projective canonical model. Let \(\Sigma\)
be a conjugation-stable set of embeddings of \(E\) in \(\mathbb C\).
The full arithmetic Chow group of the generic fibre uses
all embeddings in the sense of \cite{GilSoule}. To work at
one infinite place, use either its real embedding or a conjugate
pair, in the latter case recording only one member of the pair.
A class in \(\widehat{\operatorname{CH}}^r_\Sigma(X)_{\mathbb C}\)
is represented by a cycle \(C/E\) and a tuple of Green currents
\(g_\sigma\) on \(X_\sigma(\mathbb C)\). We complexify the algebraic
and current coefficients. On bidegree \((r-1,r-1)\) the tuple
has the signed conjugation invariance
\[
       c_\sigma^*g_{\bar\sigma}=(-1)^{r-1}g_\sigma .
\]
At a real embedding one may also map this group to the
single-embedding convention of \cite[\S2.2]{Sankaran} by forgetting
the signed invariance. The corresponding specialization of a
principal divisor is represented by its logarithm on each
complex fibre. In a tuple of currents, exactness always means
exactness modulo \(\operatorname{im}\partial+
\operatorname{im}\bar\partial\), with the same conjugation convention.
The operator \(a\) sends a form or current with smooth \(dd^c\) to
the class with zero algebraic cycle. We write
\[
 \zeta(C,g)=[C],\qquad
 \omega(C,g)_\sigma=dd^c g_\sigma+\delta_{C_\sigma}.
\]
In particular, the cohomology class of \(\omega(C,g)_\sigma\) is
the cycle class of \(\zeta(C,g)\) at \(\sigma\).

The modularity problem uses \(1\leq r\leq p=\dim X\).
The coefficient conventions also apply in arithmetic
degree \(p+1\) for the product formula. Put \(s=r-1\)
and use the coefficients \(\widehat C_X(T,Y,\varphi)\) with
the Garc\'ia--Sankaran Green currents \cite[Definitions~4.3.5
and 4.4.2 in the preprint]{GarciaSankaran}. At the distinguished orthogonal embedding, formula (4.3.6) of
\cite{Howard} gives the normalized coefficients.
At a singular index of rank \(b\), the Green equation is
written with \(\delta_{C_0}\Omega^{r-b}\), where \(C_0\)
is the incidence cycle in codimension \(b\). The arithmetic
class in degree \(r\) is defined using the arithmetic
cotautological Chern class, with the normalized Green
correction. Concretely, a rational splitting of the
null block reduces to the nonsingular incidence class,
its arithmetic cotautological power, and a closed
determinant term. Example~4.4.3 of the preprint
\cite{GarciaSankaran} and (4.3.6) of \cite{Howard} give
this prescription. The curvature of the resulting class,
with the singular indices included, is exactly the
\(T\)-th coefficient of the Kudla--Millson series
\cite{KudlaMillson}, by the Green equation of
\cite[Theorem~1.1.1 in the preprint]{GarciaSankaran}.
At a definite real place the Schwartz form is the Gaussian.
At the active real place the relevant degree of the
Kudla--Millson form has the same weight as the Gaussian
for the original dimension. This gives the parallel weight and
finite Weil action of the curvature series. The underlying
algebraic series is the one in Theorem~\ref{thm:kudla},
or in \cite[Theorem~A]{Raum} for the unitary case.

For clarity about singular coefficients, let \(C_0\) be the
underlying incidence cycle before adding cotautological powers.
The logarithmic determinant modification of the Green
current is a scalar at each embedding times
\(\delta_{C_0}\Omega^j\) for an appropriate \(j\), where
\(\Omega\) is the cotautological Chern form. The scalar is constant
on \(X_\sigma\), though it may depend on \(T,Y\).
The metric shift between Howard's and Garc\'ia--Sankaran's
versions of the cotautological line is of the same kind.
For a single embedding a nonzero rational constant on \(C_0\)
kills \((0,\delta_{C_0})\) with complex coefficients
\cite[Remarks~2.1 and 2.3]{Sankaran}.
For several embeddings, the vectors
\((\log|\sigma(u)|^2)_\sigma\), \(u\in E^\times\), span all
conjugation-compatible real scalar tuples by weak approximation.
Multiplying the resulting relation by cotautological powers
kills the corrections at all places simultaneously.
Their curvatures are zero in either convention.
We keep the full normalized Howard classes whenever rational
arithmetic coefficients are specified.

For a unitary group we use one CM-type representative over
each real place of \(F\). Write the Hermitian pairing
conjugate-linear in the first variable, so
\(T(xA)=A^*T(x)A\) for a column tuple \(x\).
The holomorphic section at a negative line \(l\) is
\(s_x(z)=(x,z)\) for \(z\in l\). Consequently
\(s_{xA}=s_x\overline A\). We factor the positive Hermitian
imaginary part as \(Y=AA^*\). Then
\(\operatorname{tr}(TY)=\operatorname{tr}(T(xA))\).
With the convention of a pairing linear in the first variable
the same identities are obtained by transposing the Hermitian
Fourier data. At a conjugate embedding we transport the
whole Green current by signed conjugation. In local tuple
coordinates this conjugates both the tuple and its factor \(A\).
All archimedean forms use this common Fourier convention.

By smooth modularity of an arithmetic series we mean the following
version of \cite[\S2.6]{Sankaran}, with the full Hilbert--Siegel group
in place of its Jacobi subgroup. Its Fourier coefficients admit a
realization by a finite sum $\sum_i f_i\widehat b_i+a(\eta)$, where
the $\widehat b_i$ are fixed arithmetic classes, each $f_i$ is a
smooth scalar modular form, and $\eta$ is a smooth form-valued
modular function of the same weight with values in $A^{s,s}(X)$.
These representatives obey the finite Weil transformation law as the test
function varies. Their Fourier coefficients are taken at fixed imaginary part. All the form-valued functions below are smooth
for the usual Fr\'echet topology on forms on $X(\mathbb C)$.

\begin{lemma}\label{lem:arith-kernel}
For a smooth projective \(X/E\) the kernel
\(E_X^r=\ker(\zeta,\omega)\) is a quotient of the
finite-dimensional space of signed compatible tuples of
harmonic \((s,s)\)-forms on the chosen complex fibres.
One can use any family of compatible K\"ahler metrics.
\end{lemma}
\begin{proof}
If the algebraic part of a representative is rationally equivalent
to zero, subtract the corresponding finite combination of principal
arithmetic divisors. A class in the joint kernel can thus be represented
as $(0,h)$ with $dd^ch=0$. Its current modulo
$\operatorname{im}\partial+\operatorname{im}\bar\partial$ is an
Aeppli class. On a compact K\"ahler manifold such classes of currents
are represented by harmonic forms, by the $\partial\bar\partial$-lemma
and elliptic Hodge theory. Further principal arithmetic relations give a quotient of
this space. All these identifications are compatible with
signed conjugation, so one may average the choices of
harmonic representatives on the finite union of fibres.
\end{proof}

Choose a continuous linear operator $D$ which assigns to each smooth
de Rham exact closed form of type $(r,r)$ a smooth $(s,s)$-form with
$dd^c D\xi=\xi$. Such an operator exists on any compact K\"ahler
manifold. For example the Green operator of the Bott--Chern
Laplacian and the adjoint of $\partial\bar\partial$ give the right
inverse on its $\partial\bar\partial$-exact summand, with the scalar
adjusted to the chosen normalization of $d^c$. Elliptic regularity
gives continuity for smooth forms. The real and imaginary parts can
equivalently be treated separately.

\begin{proposition}\label{prop:arith-base}
Suppose \(E_X^r=0\) and the ordinary Chow and curvature
series have their stated modular transformation laws.
Then the normalized arithmetic series of \(X\) is smoothly
modular in genus \(r\).
\end{proposition}
\begin{proof}
Fix a test function and take a basis $b_1,\ldots,b_j$ of the span
of the ordinary Fourier coefficients, which is finite-dimensional by
Theorem~\ref{thm:kudla} in the orthogonal case or by
\cite[Theorem~A]{Raum} and descent in the unitary case.
Choose arithmetic lifts $\widehat b_i$.
Writing its ordinary generating series as $\sum_i b_i f_i$ gives
holomorphic scalar modular forms $f_i$. For all the rational
transformations of the test one can use a common linear section of $\zeta$ on the ambient Chow group and apply it coefficientwise, with only finite sums at each tested scalar level.
It follows that
\[
 \eta(Z)=D\left(\Theta_{\mathrm{KM}}(Z)-
                       \sum_i f_i(Z)\omega(\widehat b_i)\right)
\]
is well-defined. Indeed the closed form in parentheses has vanishing
cohomology class coefficientwise by the Green equation. The
cohomological projection is continuous, the two cohomological
series converge and Fourier coefficients determine the resulting
function. The operator \(D\) acts only in the \(X\) variable.
For a tuple of all places take the direct sum of the operators
and average under signed conjugation. The resulting \(\eta\)
is a smooth form-valued modular function with the required
transformation law.

The Fourier coefficients of $\sum_i f_i\widehat b_i+a(\eta)$ have
the prescribed ordinary classes and curvatures. By the kernel hypothesis
they equal $\widehat C_X(T,Y,\varphi)$, for every $T$ and all $Y$.
\end{proof}

\subsection{Harmonic classes and the stable-range input}

\begin{lemma}\label{lem:simultaneous-infinity-regulator}
Suppose \(H^{s,s}(X_\sigma(\mathbb C),\mathbb C)\) is spanned by
classes of geometric codimension-\(s\) cycles for every
\(\sigma\in\Sigma\). Then the kernel of \((\zeta,\omega)\)
in degree \(s+1\) is zero.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:arith-kernel}, it suffices to kill the classes
of harmonic tuples coming from algebraic cycles on each fibre.
Such a geometric cycle can be taken over a finite extension
\(E'/E\) at a chosen extension \(\rho_0\) of \(\sigma\).
Indeed, a complex subvariety is a point of a Hilbert scheme
of finite type for its Hilbert polynomial. Its geometric
connected component is defined over \(\overline E\) and
contains an \(\overline E\)-point. The cycle class in the fixed
variety is constant on this connected component, by flatness
of the universal family and invariance of cycle classes under
algebraic equivalence. It is therefore enough to treat a
cycle \(A\) over \(E'\).

For \(u\in E'{}^\times\), regard \(u\) as a constant rational
function on each integral constituent of \(A\).
Push the resulting principal arithmetic divisor down to \(X/E\).
Its algebraic cycle is zero, and at \(\sigma\) its current is
\[
          -\sum_{\rho|\sigma}\log|\rho(u)|^2\,\delta_{A^\rho}.
\]
This follows from the norm of the function under the finite
pushforward, with the multiplicities of the cycle retained.
Weak approximation on \(E'\) shows that the vectors
\((\log|\rho(u)|^2)_{[\rho]}\) span the entire real space at the
distinct infinite places of \(E'\). Indeed their image is dense,
and a linear subspace of a finite-dimensional real space is
closed. A finite linear combination of these principal relations
therefore isolates the place of \(\rho_0\). If \(\sigma\) is
nonreal, it gives the desired cycle and its conjugate on the two
different fibres. At a real embedding it gives either the given
real cycle or the sum of the cycle and its conjugate on the
same fibre, with the signed action on integration currents.
These symmetrizations span the signed invariant space by
averaging the full geometric cycle span.
The \(\partial\bar\partial\)-lemma identifies the class of each
such current with that of its harmonic representative.
\end{proof}

For orthogonal Shimura varieties attached to the special orthogonal
group, the cohomological input is \cite[Theorems~1.9 and 11.10]{BMM}.
In the range \(s<(p+1)/3\), the special-cycle classes and
cotautological powers span \(H^{s,s}\) on every connected compact
quotient of dimension \(p\). The description in
\cite[\S\S10.3, 11.2, and 13.4]{BMM} identifies the appropriate
primitive summands. Equivalently, to pass from the spanning
statement about the primitive projections to the full diagonal
space, use the decomposition
\[
 H^{s,s}=H^{s,s}_{\rm prim}\oplus L H^{s-1,s-1}
\]
when \(2s\leq p\), and induction from \(H^{0,0}\).
Here \(L\) is the algebraic Lefschetz class. The analogous
statement for compact congruence ball quotients in the range
\(s\leq p/3\) is \cite[Corollaries~1.3--1.4]{BMMball}.
In bounded dimension the same statements apply to the
Lefschetz-dual range obtained by \(s\mapsto p-s\).
Lemma~\ref{lem:simultaneous-infinity-regulator} permits us
to use geometric cycle classes in these statements.

These spanning results use endoscopic classification.
The condition on stabilization in the orthogonal result is
stated explicitly in \cite[\S1.20]{BMM}. For the weighted
fundamental lemma in the subsequent stabilization, see
\cite{HD}. Theorem~\ref{thm:arith-all} is formulated with
the required geometric spanning statement as an input.
The geometric convergence and the arithmetic product and
genus-two comparison results have proofs independent of
this endoscopic input.

\subsection{Ordinary Chow classes on canonical models}

Base change from a number field \(E\) to \(\mathbb C\) is
injective on the ordinary Chow group with rational coefficients.
A rational equivalence holding after this base change is
defined over a finitely generated extension of \(E\).
Spread out its finitely many cycles and functions, specialize
at a closed point of a smooth open model of that extension,
and push down from the resulting finite residue extension.
The composition with restriction multiplies by its degree.
The same argument works after complexifying the algebraic
coefficients. Applying Fourier coefficient interpolation in
the finite-dimensional scalar modular-form space therefore
descends a modular identity for cycles already defined over \(E\).
This applies to the ordinary series in \cite[Theorem~A and
Corollary~B]{Raum}. To handle any finite test, choose a
sufficiently small even Hermitian lattice, so its discriminant
module contains the support and its coset tests span the given
finite test. Refine the neat level to fix its cosets and use
normalized finite pushforward. The finite-dimensional curvature
correction may then be constructed over the original
canonical model through Proposition~\ref{prop:arith-base}.

\subsection{Spin and special orthogonal levels}
Let $\rho:\widetilde G=\operatorname{GSpin}(V)\to G=\operatorname{SO}(V)$
and let $K_f\subset\widetilde G(\mathbb A_f)$ be a neat compact open,
in the adelic sense of \cite[\S0.6]{Pink}.
Its image $K_0=\rho K_f$ is compact open since $\rho$ is a smooth surjection
with kernel $\mathbb G_m$, surjective on local points by Hilbert 90 and
on hyperspecial integral points outside finitely many places.
The image is neat as well. Indeed, append a faithful representation of $G$
pulled back by $\rho$ to a faithful representation of $\widetilde G$.
For each finite prime, the subgroup generated by the eigenvalues in the
$G$-representation is contained in that generated by the eigenvalues in
the direct sum. Neatness in the latter is independent of the chosen
faithful representation and passes to the former by the defining
intersection of torsion subgroups.
The projection of Shimura data therefore induces on the selected
components a finite \'etale map $X\to Y$ after base change to the
field of definition $E_X$ of the source component. The target
component is defined over a subfield of $E_X$ because the map is defined
over the common reflex field, and every Galois automorphism preserving
the source component preserves its image. On the common domain its
group inclusion is
\[
 \rho\bigl(\widetilde G(F)^+\cap K_f\bigr)
 \ \subset\ G(F)^+\cap K_0.
\]
Both groups are arithmetic lattices in the same real group, so the
displayed inclusion has finite index. The sign is the component
preserving one at the distinguished real place and imposes no additional
condition at the definite places. Hilbert 90 over $F$ identifies the right
group with the effective group of \cite[\S9.2]{BMM}, where the inverse
image of $K_0$ contains the entire finite adelic center.

For every $K_f$-invariant test $\varphi$ on $V(\mathbb A_f)^r$ the
action on vectors factors through $K_0$. The weighted arithmetic
coefficients on $X$ pull back from $Y$. For the Green components this
is the identical sum over rational tuples on the common domain. For the
algebraic components the pullback splits each target orbit into the
source orbits it contains by finite \'etale base change for the maps of the
stabilizer quotients. The cotautological class and its metric pull back.
Thus the stable-range arithmetic construction on the
special orthogonal quotient pulls back to the spin quotient.

For the ordinary Chow series, one can also proceed in the
other direction. Refine the spin level inside the inverse
image of the prescribed special orthogonal level.
Finite surjectivity follows from Hilbert 90 on rational and
finite adelic points and finite index on stabilizers.
The weighted cycles pull back with the same tests, and
normalized finite pushforward gives the series at the special
orthogonal level. These comparisons are on canonical models,
so pullback and restriction to a defined geometric component
also give the stated coefficient comparisons after base change.

\section{Orthogonal arithmetic modularity}\label{sec:arith-embedding}

We use the normalization $\widehat C$ of \cite[Corollary~4.4.3]{Howard}.
Let $V_0$ have signature $(p,2)$ at $\sigma_0$ and be positive definite
at all the other real places. We assume $[F:\mathbb Q]>1$, and write
$X$ for its compact orthogonal Shimura variety at a fixed neat level.
Let $r$ be the genus, with $1\le r\le p$. Write
\(Z=U+iY\) and
\(q^T=\exp(2\pi i\sum_\sigma\operatorname{tr}(T_\sigma Z_\sigma))\).
All smoothness statements on \(Y\) are local on its positive
cone. We first control the terms with empty cycle. Then we use
a coefficientwise pullback to pass from an ambient Shimura
variety in the stable range to \(X\).

\subsection{Fourier terms with empty cycle}

\begin{lemma}\label{lem:negative-green-decay}
For a fixed finite Schwartz function $\varphi$, the non-totally-
semidefinite Fourier terms of $\widehat C_X(T,Y,\varphi)$ are represented
by a series of smooth $(r-1,r-1)$-forms
\[
  \sum_{T\not\succeq0} \mathfrak g_X^\circ(T,Y,\varphi)q^T .
\]
This series and its derivatives in both symmetric-domain and Shimura
variety variables converge absolutely, uniformly on compact sets.
The assertion includes singular matrices $T$ having a negative eigenvalue.
\end{lemma}

\begin{proof}
On each of the finitely many connected-component charts of $X$, the
rational tuples $x$ with nonzero Schwartz weight lie in a fixed
fractional $\mathcal O_F$-lattice in $V_0^r$. Since $X$ is compact, its
archimedean variable $z$ may be estimated on finitely many relatively
compact lifts to the orthogonal domain. Use Euclidean coordinate norms
to put $H(x)=1+\max_\sigma\|x_\sigma\|$. For a represented index
$T=T(x)$ outside the semidefinite cone, $T_{\sigma_0}$ has a negative eigenvalue because all other places are definite. Every nonzero eigenvalue
of $T_{\sigma_0}$ has absolute value $\gg H(x)^{-A}$ for a fixed $A$.
Indeed, if $s=\operatorname{rank}T$, the product of the nonzero
eigenvalues is, up to sign, the coefficient of degree $r-s$ in
$\det(tI-T)$. This coefficient is a nonzero element of a fixed
fractional ideal, so its field norm is bounded below in absolute value.
At every embedding all matrix entries are $O(H(x)^2)$, which gives the
claimed bound first for the product and then for each nonzero eigenvalue.

At $\sigma_0$, decompose $V_{0,\sigma_0}$ into the negative plane of $z$
and its positive orthogonal complement, using the positive and negative
norms on these two summands. Set $\alpha=Y_{\sigma_0}^{1/2}$, and let
$h=h(s(x_{\sigma_0}\alpha))(z)$ be the sum of the squared metric norms
of the associated sections of the dual tautological line. With the metric
of \cite[(4.1.5)]{Howard} this is the sum of the squared lengths of the
negative projections of the columns of $x_{\sigma_0}\alpha$.
The Frobenius norm squared of the negative projections before multiplication
by $\alpha$ bounds below twice the absolute value of the most negative
eigenvalue of $T_{\sigma_0}$. This follows by testing the Gram matrix
on a unit eigenvector and discarding its nonnegative projected norm.
Consequently $h\gg H(x)^{-A}$ uniformly for $Y$ in a compact subset of
the positive cone. More precisely, the exact majorant identity is
\[
 \operatorname{tr}(T_{\sigma_0}Y_{\sigma_0})+h
       =\tfrac12\|x_{\sigma_0}\alpha\|_z^2
\]
with the norm on the right obtained by reversing the sign on
the negative plane. In an orthonormal negative basis \(e_1,e_2\),
the vector \(e_1+i e_2\) has tautological norm one in the metric
(4.1.5) of \cite{Howard}. Its pairing with a real column \(v\)
therefore has squared norm \(|(v,e_1)|^2+|(v,e_2)|^2\).
Summing these contributions verifies the coefficient of \(h\)
in the identity. In the unitary case the same computation uses
a unit vector in the negative line, with \(T(xA)=A^*T(x)A\). Adding the positive definite quadratic terms at the remaining
embeddings therefore gives
\[
   \sum_\sigma\operatorname{tr}(T_\sigma Y_\sigma)+h\gg
                      (H(x)-1)^2
\]
on the compact sets under consideration.

For completeness, use the unreduced tuple in the Green integral. Its
zero locus is empty. The regularized integral at parameter zero there
is the ordinary integral, including for a tuple of deficient rank
\cite[Proposition~2.6.6 and Section~4.3]{GarciaSankaran}.
In the orthogonal case its integrand at $t\ge1$ is a finite sum of
smooth terms $t^j\eta_j(s(x\alpha))e^{-2\pi t h}\,dt/t$ with
$0\le j\le r-1$, up to a dimensional constant
\cite[(3.1.11)--(3.1.14)]{Howard}.
The coefficients and all their derivatives on compact charts grow at
most polynomially in $H(x)$. This follows also from the local formula
for $\eta(s_j)$ in a holomorphic line frame, in which the apparent
division by $h(s_j)$ cancels and the expression is quadratic in the
section and its first derivative. Differentiating in $Y,z,U$ contributes
only additional powers of $t$ and polynomial factors in $H(x)$.
For any such power, factoring out $e^{-2\pi h}$ leaves an integral
bounded by a polynomial in $1+h^{-1}$, by the substitution $t=1+u$.
The lower bound for $h$ and the majorant identity thus bound each
differentiated, Fourier-weighted summand by
\[
                 C H(x)^{A'}e^{-c(H(x)-1)^2}.
\]
This is summable on the fixed Minkowski lattice. For these indices the
cycle vanishes, so the degenerate metric and logarithmic corrections
make no contribution and the Green form represents the claimed class
\cite[(4.3.6) and Remark~4.3.7]{Howard}. All estimates are obtained
before grouping by $T$.
\end{proof}

\subsection{Pullback at a fixed level and component}
Fix a special orthogonal source level $K_0$ and a $K_0$-invariant test
$\varphi_0$. For each auxiliary $W$ and integral-valued finite test
$\psi$ on $W^r$, choose the ambient level $K\supset K_0$.
\cite[Proposition~1.15]{Deligne}, applied with this
fixed $K_0$, permits $K$ sufficiently small among the compact opens
containing $K_0$ so that $M_0\to M$ is a closed immersion. The inclusion
of the source group acts trivially on $W$, so one can also intersect
with $\operatorname{Stab}(\varphi_0\otimes\psi)$. Closed immersion
persists after shrinking the target level while retaining $K_0$ since its lift factors through a section of the separated base change to $M_0$.

For clarity one can arrange smoothness of the full ambient space
while leaving a neat $K_0$ fixed. In a faithful $N$-dimensional rational
representation of the ambient special orthogonal group, the
characteristic polynomials of nonidentity rational torsion elements
belong to a finite collection of products of cyclotomic polynomials of degrees bounded by $N$. The adelic fibers of these
characteristic polynomials are closed, and none meets $K_0$ by
adelic neatness. Choose a compact open neighborhood subgroup of $K_0$
disjoint from their union. Such subgroups form a neighborhood base,
by multiplying $K_0$ by successively smaller open normal subgroups of
one ambient compact open containing $K_0$. No conjugate of the new
level contains rational torsion. Thus all its arithmetic component
groups act freely on the domain. This supplies the smooth quotients
in Howard, Hypothesis~4.4.1 and Corollary~4.4.3. Complex-valued test
functions reduce by linearity to integral-valued tests since each
is a finite linear combination of the characteristic functions of
its $K_0$-invariant nonzero value sets.

The full Shimura morphism $i:M_0\to M$ is defined over $\sigma(F)$.
Let $X$ be the chosen component, defined over $E_X\subset\mathbb C$,
and let $Y$ be the unique geometric component of $M$ containing $i(X)$.
The action of $\operatorname{Gal}(\overline{\mathbb Q}/E_X)$ preserves
$i(X)$ and therefore $Y$. Hence the field of definition of $Y$ is
contained in $E_X$, and $i$ induces $i_X:X\to Y_{E_X}$.
In Howard, \S2.3, the arithmetic group on $M$ uses the real embedding
$\sigma$ and signed complex-conjugation-invariant currents. Forget the
real structure, extend coefficients to $\mathbb C$, base change the
algebraic cycles to $E_X$, and restrict the currents at its specified
embedding to the component. This operation respects arithmetic rational equivalence because a principal cycle and its logarithmic current restrict to
the corresponding sum of principal pairs, and the image of
$\partial+\bar\partial$ restricts into the same image. Applying it to
Howard's equality on $M_0$, and using functoriality of arithmetic
pullback for smooth projective spaces, gives the asserted coefficient
identity on $X$ with $i_X^*$ on the left. In particular no descent or
single-embedding pushforward through an extension of number fields
is involved.

\subsection{Division by a definite theta series}

\begin{proposition}\label{prop:arith-theta-removal}
Suppose the generating series for the normalized arithmetic classes
of $V=V_0\perp W$ is smoothly modular in the sense used above for all
finite Schwartz functions, with $W$ totally positive definite. Then the
same conclusion holds for $V_0$. This implication requires only that
the geometric generating series and the smooth curvature theta series
on $X$ are already modular.
\end{proposition}

\begin{proof}
Use the fixed projection to the finite-dimensional residual space
\[
            E_X=\ker(\mathrm{forget},\mathrm{curvature})
\]
in the complex-current coefficient convention of this paper. Explicitly,
choose linear arithmetic lifts $c\mapsto\widetilde c$ of ordinary
Chow classes and a continuous linear right inverse $D$ for $dd^c$ on
exact $(r,r)$-forms on the compact K\"ahler manifold. Define
\[
 P(x)=x-\widetilde{\mathrm{forget}(x)}
      -a\bigl(D(\mathrm{curvature}(x)-
             \mathrm{curvature}(\widetilde{\mathrm{forget}(x)}))\bigr).
\]
On every finite-dimensional span of ordinary Fourier coefficients,
the section is used only on a fixed finite basis. The restriction of $P$ to smooth form classes is continuous because on $a(\eta)$ it is the class of
$\eta-Ddd^c\eta$ in the quotient of Aeppli cohomology by the regulator
image. This uses the compact K\"ahler $dd^c$ lemma and harmonic projection.
A finite sum of fixed arithmetic classes times smooth functions plus
$a$ of a smooth form-valued function thus maps under $P$ to a smooth
$E_X$-valued function.

Write $R_T(Y)=P(\widehat C_X(T,Y,\varphi))$.
The preceding lemma and continuity give an actual smooth periodic
function $R_-(Z)=\sum_{T\not\succeq0}R_T(Y)q^T$. Write $R_+$ for the
remaining semidefinite coefficient array, for which no growth estimate
is assumed at this point. For an integral finite Schwartz function
$\psi$ on $W^r$, let $B_\psi$ denote $P$ applied to the smooth arithmetic
generating function for $\varphi\otimes\psi$ on the larger variety,
pulled back to $X$. The preceding fixed-level construction
identifies each such pullback with the restriction of Howard's
Corollary~4.4.3 over the original component field. The component
pullback on smooth form classes is the usual continuous pullback.

Let $\theta_\psi=\sum_{y\in W(F)^r}\psi(y)q^{T(y)}$.
Howard's coefficient identity gives that the Fourier coefficients of
the actual smooth function
\[
                      B_\psi-\theta_\psi R_-
\]
are those of the formal product $\theta_\psi R_+$. In this assertion,
the semidefinite terms in any fixed coefficient form a finite sum,
since $T_0+T(y)=T$ with $T_0\succeq0$ bounds the lengths of $y$ at
all embeddings. The complementary terms are absolutely convergent in
smooth forms after Fourier weighting by Lemma~\ref{lem:negative-green-decay}
and Gaussian convergence of $\theta_\psi$. Thus applying $P$ to the
coefficient identity requires no unspecified topology on arithmetic
Chow groups. Thus the division concerns precisely the part with
semidefinite support, after subtraction of the smooth
empty-cycle series.

Fix a compact set of imaginary parts with nonempty interior and
let $L_W\subset W(F)$ be a full lattice. Take
$\psi_m=\mathbf{1}_{(m\widehat L_W)^r}$ and let
$\theta_m=\theta_{\psi_m}$. Uniformly in the real parts and the chosen
imaginary parts,
\[
          \sum_{0\ne y\in mL_W^r}|q^{T(y)}|<\tfrac12
\]
for all sufficiently large $m$, by the positive definiteness at all
embeddings. Thus $1/\theta_m=\sum_{j\ge0}(-1)^j(\theta_m-1)^j$ is a
convergent series on this tube, with totally positive semidefinite
Fourier support. Its formal coefficients agree with those of the inverse
in the semidefinite monoid algebra. Indeed its nonconstant exponents
have a positive lower bound for their total trace, so only finitely
many terms contribute at a fixed exponent. The smooth function
\[
              R^{(m)}_+=(B_{\psi_m}-\theta_m R_-)/\theta_m
\]
on the tube has exactly the prescribed coefficients $R_T(Y)$ for
$T\succeq0$ and zero elsewhere. To see this, the numerator's Fourier
array is $\theta_m R_+$. Smoothness on the real torus permits
multiplication of its Fourier expansion by the absolutely convergent
inverse. In the remaining semidefinite convolution each coefficient is
a finite sum, and the inverse identity recovers $R_+$. All arrays may
be compared on a common finite cover of the real translation torus.
On overlaps the recovered functions agree by uniqueness of Fourier
coefficients. Thus $R=R_-+R_+$ is a global smooth $E_X$-valued function
with the desired coefficients. In particular this proves the required regularity of \(R_+\)
from the known smooth numerator.

Now $B_\psi=\theta_\psi R$ for every finite Schwartz function $\psi$,
by the coefficient identity and Fourier uniqueness. This equality also
holds for all finite Weil translates of the two Schwartz factors.
For a rational symplectic transformation, choose an ambient
level fixing the two tests and their finite Weil translates.
One can use this level for the two coefficient identities, since
further refinement preserves the weighted classes under pullback.
Apply the modular laws on \(V\) and on \(W\), together with the
factorization of their Weil representations. These show that the required transformation law for
$R$ holds after multiplication by the translated theta series of $W$.
Choose a nonzero theta series. Its translate is holomorphic and nonzero
on a dense open set, so the equality extends everywhere by continuity.
The choices of level and the finite pullbacks are compatible with
Schwartz linearity and with the fixed projection $P$ on $X$.
Finally restore the already modular ordinary Chow series using its
finitely many arithmetic lifts and restore the curvature correction
using $a(D(\,cdot\,))$. Together with $R$ this gives the asserted
finite sum of smooth scalar modular functions times fixed arithmetic
classes plus a smooth form-valued modular correction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arith-all} at one orthogonal embedding]
Fix $r=g$. For a source of dimension $p$, choose any totally positive
definite $W/F$ of dimension $b$ sufficiently large that
$r-1<(p+b+1)/3$. The enlarged variety remains anisotropic. Apply the stable-range input and
Lemma~\ref{lem:simultaneous-infinity-regulator} to the
special orthogonal component at the chosen place. This
gives the kernel vanishing needed by
Proposition~\ref{prop:arith-base}. Proposition~\ref{prop:arith-theta-removal}
and the preceding component calculation now give the assertion at the
original special orthogonal level and field. Pullback under the
finite \'etale projection of connected components gives the
spin-similitude assertion for the prescribed test. The unitary case is
proved in Theorem~\ref{thm:unitary-arch-all}.
\end{proof}

\section{Arithmetic special cycles on compact unitary Shimura varieties}
\label{sec:unitary-arithmetic}

Let $K/F$ be a CM extension of a totally real field of degree greater than
one. Let $V$ be a Hermitian space over $K$ of dimension $p+1$, of
signature $(p,1)$ at a distinguished infinite place of $F$ and positive
definite at the others. We consider a connected compact congruence ball
quotient $X$ at neat level, with its connected canonical model over a
number field $E\subset\mathbb C$ containing the specified copy of $K$.
The arithmetic Chow group uses this one complex embedding and the
complex coefficients for both cycles and currents defined above. We
use the Garc\'ia--Sankaran arithmetic classes of the canonical model,
restricting to this complex fibre. The genus $r$ satisfies $1\le r\le p$.
The weight and finite Weil representation are the ones of the geometric unitary series. In the scalar holomorphic normalization the weight is
$p+1$. We use smooth modularity in the sense of
\cite[Definition~2.7]{Sankaran} with the Hermitian upper
half-space and the arithmetic type of \cite[Theorem~A]{Raum}.
Explicitly one has the
vector-valued transformation law for $\mathrm{SU}_{r,r}(\mathcal O_F)$. Each scalar test gives a modular function for a congruence subgroup of
$\mathrm U_{r,r}(\mathcal O_F)$.

In the curvature series the maximal-compact character
in \cite[(2.5.18) in the preprint]{GarciaSankaran} has two
determinant exponents whose difference is \(p+1\).
On the special unitary modular group it is the scalar type
of weight \(p+1\). We use compatible splittings
for the source and its definite enlargement. The relative
determinant character disappears on the special unitary group,
and using a common finite congruence subgroup gives the scalar
formulation. The Weil action in this normalization agrees
with that of the ordinary series because the finite test and
the moment matrix are the same.

\begin{theorem}\label{thm:unitary-arch-stable}
Assume the unitary Hodge-spanning input of Theorem~\ref{thm:arith-all}.
Set $s=r-1$. If $\min(s,p-s)\le p/3$, the complete arithmetic special
cycle series of $X$ is smoothly Hermitian Hilbert modular in genus $r$.
It admits a finite arithmetic-class expansion plus a smoothly modular
form-valued correction.
\end{theorem}

\begin{proof}
Use the unitary spanning result in
Section~\ref{sec:arith-core} and apply
Lemma~\ref{lem:simultaneous-infinity-regulator}. The ordinary
series and the finite Weil transformation law are supplied by
\cite[Theorem~A]{Raum} and the descent in
Section~\ref{sec:arith-core}. The curvature is the Hermitian
Kudla--Millson series by \cite[Proposition~4.4.1 in the preprint]{GarciaSankaran}.
Proposition~\ref{prop:arith-base} then gives the asserted
smooth modular representative.
\end{proof}

\begin{lemma}[Companions of a definite enlargement]\label{lem:compatible-companions}
For the inclusions \(V_0\subset V_0\perp W\) of standard
orthogonal or unitary isometry groups used here, the conjugate
canonical fibres at each embedding can be described using a
companion \(V_0[k]\) and its enlargement \(V_0[k]\perp W\).
The finite adelic identifications are compatible with the
inclusion and are the identity on \(W\). The algebraic normal
sections for a rational \(y\in W\) become the normal sections
for the same \(y\) at each embedding.
\end{lemma}

\begin{proof}
The companion description at one embedding is
\cite[\S\S4.1 and 4.4 in the preprint]{GarciaSankaran}.
For compatibility, choose the special point used to describe
conjugation on the smaller symmetric domain. The twisting
torus is then in the smaller isometry group and acts trivially
on the summand \(W\). In the unitary case the active
cocharacter on the standard module is represented by
\(\operatorname{diag}(1_{p},\bar z/z)\); the definite summands
have the trivial cocharacter. The orthogonal cocharacter
acts on the negative plane in \(V_0\).
Functoriality of conjugation of Shimura data
\cite{MilneConj} twists the smaller standard module and
keeps the trivial module \(W\) unchanged. The resulting
finite identifications restrict to the original identification
of \(W\) because the finite twisting comparisons also act
trivially on that summand. The defining incidence equations
and the normal-bundle map are induced by pairing with the
standard module. The canonical models of these automorphic
bundles and their maps are functorial
\cite[\S5]{MilneBundles}. Hence a rational \(y\) determines the
same algebraic normal section under the indicated comparison,
with its coefficients evaluated at the respective embedding.
\end{proof}

\begin{lemma}[All-place specialization]\label{lem:all-place-specialization}
Let \(i:X_0\hookrightarrow X\) be a closed immersion of smooth
projective varieties over a number field \(E\), and let
\(\pi:N_{X_0/X}\to X_0\) be its normal bundle. In the
arithmetic Chow groups with all infinite places, specialization is
\(\pi^*i^*\), and \(\pi^*\) is injective.
\end{lemma}

\begin{proof}
Regard \(X_0\) and \(X\) as smooth projective \(\mathbb Q\)-schemes
by composing their structure maps with the finite \'etale map
\(\operatorname{Spec}E\to\operatorname{Spec}\mathbb Q\).
Their underlying schemes, immersion and normal bundle do not change.
At the real embedding of \(\mathbb Q\) the complex fibre of either
scheme is the disjoint union of all its \(E\)-fibres. The real
involution exchanges the conjugate summands. Thus the
single-real-embedding arithmetic Chow group over \(\mathbb Q\)
is exactly the all-place group over \(E\), including the algebraic
principal relations. The same identification holds on the normal
bundle. Hu's specialization theorem and the injectivity of
normal-bundle pullback, in the form
\cite[Theorem~2.3.1 and Proposition~2.3.3]{Howard}, apply to these
\(\mathbb Q\)-schemes. Their maps come from the same algebraic
deformation and the corresponding complex calculations on each
summand. The same specialization identity holds with complex
coefficients. For arithmetic cycles with real currents this
is the identity just proved. Complex coefficients act
linearly on the principal relations, and on classes with
zero algebraic part the specialization is the ordinary
restriction of smooth forms followed by normal-bundle
pullback. These descriptions descend to complex-valued
current spaces.

For injectivity in the complex-current convention, use the
arithmetic exact sequence in the proof of
\cite[Proposition~2.3.3]{Howard}, with the ordinary and higher
Chow groups tensored with \(\mathbb C\). Homotopy invariance
identifies the two algebraic terms for \(X_0\) and its vector
bundle. Pullback of the smooth-form term is injective
modulo exact forms, by restriction to the zero section.
The exact sequences give the asserted injectivity in this
coefficient convention as well.
\end{proof}

\subsection{Unitary pullback and passage to all genera}

We give the unitary form of Howard's coefficient identity used here.
Howard points out in Remark~1.1.2 that his orthogonal proof also works
for the unitary signature $(p,1)$. We record the changes at the points
where complex scalars, algebraic descent or a degenerate index matter.
All lower and upper Shimura varieties can first be taken in their full
adelic form over the CM field $K$. Restriction to a component defined
over an extension $E$ gives the formulation above. Conversely, the
stable-range result applies on the full variety because its complex fibre is
a finite disjoint union of connected congruence ball quotients, so its
entire $H^{s,s}$ is generated by geometric cycles, and Lemma~\ref{lem:simultaneous-infinity-regulator}
applies over \(K\) to the full union.

\begin{proposition}\label{prop:hermitian-green-restriction}
Write $V=V_0\perp W$ over $K$, where $W$ is totally positive definite.
Choose compatible neat levels giving a closed immersion $i:X_0\to X$,
and fix a finite integral test function of the form
$\varphi_0\otimes\psi$. On the full canonical models, with
the simultaneous Green currents at all infinite places,
and after restriction to any chosen embedding,
\[
 i^*\widehat C_{V}(T,Y,\varphi_0\otimes\psi)
   =\sum_{y\in W^r}\psi(y)\,
        \widehat C_{V_0}\bigl(T-T(y),Y,\varphi_0\bigr).
\]
This coefficient formula holds through $r=\dim X_0+1$.
Here $T\in\operatorname{Herm}_r(K)$ and $Y$ is a tuple of positive
Hermitian matrices, with its distinguished component in the individual
Green currents. The semidefinite terms form a finite sum. The remaining
terms are an absolutely convergent sum of smooth forms at this index.
\end{proposition}

\begin{proof}
Put $L$ for the tautological negative line. In the convention of Section~\ref{sec:arith-core}, a
vector \(x\) defines the holomorphic section
\(s_x(z)=(x,z)\) of \(L^\vee\). Multiplication of the
column tuple by \(A\) changes the section tuple by
\(\overline A\). Garc\'ia--Sankaran, Section~2.3, identify the local
Green functions and forms with the same Koszul superconnection of a
tuple of sections of a Hermitian line as in Howard, Section~3. The local formulas in the latter
section apply to the unitary line bundle as well.
We first compute the currents on a chosen fibre
and then compare their simultaneous arithmetic classes by
Lemma~\ref{lem:all-place-specialization}.

The compact dual of the ball is the projective space of lines in
$V_{\tau}$ for the chosen complex embedding $\tau$ of $K$. Along the
smaller projective space its normal bundle is $L_0^\vee\otimes W_\tau$ since at a line $l$ the map on tangent spaces is
$\operatorname{Hom}(l,V_{0,\tau}/l)\hookrightarrow
\operatorname{Hom}(l,V_\tau/l)$. This is an equivariant identity of
homogeneous algebraic vector bundles on the compact dual, defined over
the embedded field $K$. The canonical automorphic vector bundle
construction, compatible with differentials and morphisms of Shimura
data, gives the identity on the canonical models. Explicitly the
standard de Rham bundle restricted to $X_0$ is the sum of the standard
bundle for $V_0$ and the constant $W_\tau$-bundle with its constant
connection, since the embedding acts trivially on $W$. Projecting an
infinitesimal displacement of $L_0$ to this constant summand gives
the displayed normal-bundle map, which on the compact dual is the
isomorphism just computed. Consequently the normal linear sections \(Q_j\) associated
to a rational tuple \(y_j\in W\) are algebraic over \(K\).
One can obtain them by extending the constant sections of the
\(W\)-summand to the first infinitesimal neighborhood along
the flat connection, then projecting to \(L^\vee\). Modulo the
square of the ideal of \(X_0\), the resulting sections lie in
\(L_0^\vee\otimes I/I^2\), whose dual description gives precisely
the pairing on the normal bundle. All steps commute with
base change. This is the same algebraic construction as
\cite[Lemma~4.5.3]{Howard}. Although the section $s_y$ on the
whole uniformizing domain need not descend on $X$, its first normal
derivative does descend along $X_0$. This is the algebraification
needed for specialization of an improper intersection.

Suppose first that $T$ is nonsingular. At an adelic representative
$g$ from $U(V_0)(\mathbb A_f)$, decompose each rational tuple in the
upper coefficient as $x=x_0+y$. Its weight factors as
$\varphi_0(g^{-1}x_0)\psi(y)$ and $T=T(x_0)+T(y)$. Terms with
$T_0=T(x_0)$ not totally semidefinite have no zero on $X_0$.
The pulled-back Green integral in this case is the integral for
$x_0$, since the restricted Koszul section and Hermitian line coincide.
For fixed $T$ one may sum this equality locally on $X_0$ because all large upper tuples have section norm growing quadratically in their
Minkowski norm on compact orthogonal-complement charts, by the
identity $Q_z(x,x)=Q(x,x)+2h_z(s_x)$ of Garc\'ia--Sankaran (2.3.4)--(2.3.5)
and fixed $T$. The other definite places bound the other archimedean
coordinates. Thus on a small relatively compact neighbourhood the
large-tuple smooth integrals and all derivatives are normally convergent, leaving only finitely many zero loci to exclude.

For a semidefinite $T_0$ there are finitely many $y$ at fixed $T$.
Write \(t=\operatorname{rank}T_0\) and \(b=r-t\).
Choose \(a\in\mathrm{GL}_{r}(K)\) with
\(a^*T_0a=\operatorname{diag}(S,0_b)\), where \(S\)
is nonsingular. If \(x\) is replaced by \(xa\), the
test is transported by the inverse change of coordinates
and \(Y\) is replaced by \(a^{-1}Y(a^*)^{-1}\).
This keeps \(\operatorname{tr}(T_0Y)\) fixed. It also
keeps the metric normalization of the Green form fixed:
if \(Y=AA^*\), a factor of the transformed matrix
is \(a^{-1}A\), and \((xa)(a^{-1}A)=xA\).
Replacing this factor by its Cholesky factor changes
the tuple on the right by a unitary matrix.
We use the resulting notation for the transformed data. Anisotropy over $K$ implies that then
$x_0=(x'_0,0)$, and the last $b$ coordinates $y''$ of $y$ are linearly
independent since $T$ is nonsingular. Factor the transformed positive
Hermitian matrix at the chosen place as $AA^*$ with
\[
             A=\begin{pmatrix}A_0&0\\D&B\end{pmatrix}.
\]
This is block Cholesky factorization with the last diagonal block
computed as a Schur complement. The transformed sections of the tuple
are the concatenation $(p,q)$ associated with
\[
   (x'_0+y')A_0+y''D,\qquad y''B.
\]
The first group restricts to the sections of \(x'_0A_0\)
on \(X_0\). Their common zero locus has codimension \(t\):
at a negative line \(l\) perpendicular to their positive span,
the differential in \(\operatorname{Hom}(l,V_0/l)\) surjects
onto \((l^\vee)^t\) by the nonsingularity of \(S\).
The second group vanishes on \(X_0\). On the normal bundle its
first normal derivatives are the linear sections \(Q_j\)
attached to \(y''\), followed by \(\overline B\). The
\(y''\) columns are independent in \(W\), so the normal
differential surjects onto \((l^\vee)^b\).
In local coordinates the two sets of equations have a
surjective block triangular differential at each common zero.
It follows that the specialization of their intersection has
multiplicity one on the normal incidence locus, with the
original cycle multiplicities from the quotient. They are exactly the smooth and degenerating sections
of Howard, Section~3.3, with an empty list omitted.

On $N=N_{X_0/X}$ with projection $\pi$, Howard's Propositions~3.3.2,
3.3.5 and~3.3.7 identify the specialized cycle with the proper product
of the pullback of the lower regular cycle and the fibrewise linear
intersection $Q_1=\cdots=Q_b=0$. The specialized Green current is the
star product of the corresponding Green currents modulo
$\operatorname{im}\partial+\operatorname{im}\bar\partial$. For the
linear part the specialized individual Green functions are
$-\log(2\pi e^\gamma h(Q'_j))$, where $Q'=Q\overline B$. Their
iterated star product represents
\[
   \pi^*\!\left(\widehat\omega_0^{b}
       +a(-\log|\det B|^2\,\Omega_0^{b-1})\right),
\]
where $\widehat\omega_0$ is the Chern class of $L_0^\vee$ with
Howard's constant metric rescaling and $\Omega_0$ its curvature.
For $B=I$ this follows since the $Q_j$ are algebraic sections of
$\pi^*L_0^\vee$. For a general complex $B$ permute and perform
column additions and scalings. In particular, a column addition $Q_j\mapsto
Q_j+cQ_i$ preserves $Q_j$ on $Q_i=0$, so placing that factor in the
star product against the current of $Q_i=0$ gives the same current
class. Scaling a column by $\lambda\in\mathbb C^\times$ subtracts
$\log|\lambda|^2\pi^*\Omega_0^{b-1}$. This proves the formula for
$\mathrm{GL}_b(\mathbb C)$ and is the complex version of Howard's
Lemma~4.5.5. The specialization from the tuple Green current to this
iterated star product follows by repeated Proposition~3.3.7 as in the
proof of his Proposition~4.5.2. All its sections and the correction
currents in the pure linear part are invariant under the smaller
arithmetic group. With complex coefficients the displayed logarithmic term
vanishes by the constant-function relation, after multiplying
by the arithmetic cotautological power. For the all-place
group, use the tuple of these logarithms and weak approximation
as in Section~\ref{sec:arith-core}. The same reasoning removes
the constant metric shift after specialization. The algebraic
sections \(Q_j\) themselves, before application of the complex
matrix \(B\), are common to all embeddings.

Summing the regular part over $x'_0$ descends to the weighted regular
arithmetic class on $X_0$. The mixed transgression currents descend because the explicit two-parameter integrals (3.2.3)--(3.2.4) of
Howard are equivariant. On compact normal-coordinate lifts there are
only finitely many $x'_0$ with bounded norm of the first tuple of
sections, by the majorant identity and fixed $S,y$. For the others
its squared norm $h(p)$ is $\gg\|x'_0\|^2$ in a neighbourhood of
$X_0$, while the second tuple is fixed. The integrals defining these
transgressions are polynomial factors times integrals over
$1<v<u$ with exponential $e^{-2\pi u h(p)-2\pi v h(q)}$. Hence each
of their derivatives is $O((1+\|x'_0\|)^N e^{-c\|x'_0\|^2})$ there,
including at $h(q)=0$. These smooth tails commute with specialization
by restriction to $X_0$ and pullback to $N$. The finitely many other
terms have precisely the specializable transgression currents in
Proposition~3.3.7. This justifies the summation modulo global exact
currents. The resulting product is the lower coefficient for $\operatorname{diag}(S,0_b)$. Indeed the regular tuple contributes the
regular arithmetic class, and the null block gives the tautological
power and determinant term. This is exactly the unitary singular-index
factorization in Garc\'ia--Sankaran, Example~4.4.3 and Section~5.4,
modulo the already vanishing logarithmic terms. The argument is linear
in the original tests, which may be written as finite sums of pure
tensors in the columns after a change of basis, decreasing the level
if needed.

If $T$ is singular, an additional $K$-basis change gives a zero final
block in $T$. Each represented tuple then has zero final coordinates
by anisotropy, hence so do both $x_0$ and $y$. The same factorization
reduces the identity to the nonsingular block, since $i^*$ preserves
the metrized tautological line. When $T=0$ the entire identity consists
of this line class. At $r=\dim X_0+1$ a tuple with a nonempty zero
locus on $X_0$ has positive span of dimension at most $\dim X_0$.
The regular list in the normal calculation therefore still has the
asserted proper codimension, and the same tautological excess
calculation applies in top arithmetic degree. Lemma~\ref{lem:compatible-companions} identifies the
rational \(W\)-directions at every embedding. In particular the equalities
use the same ordinary incidence cycle on the normal bundle and
the same algebraic Chern class over \(K\).
The exact-current differences at the complex places form a
tuple and can be averaged under signed conjugation.
After summing the convergent smooth parts, apply
Lemma~\ref{lem:all-place-specialization} to obtain the
pullback identity in the simultaneous group.
Restriction gives the assertion at one place.
\end{proof}

\begin{theorem}\label{thm:unitary-arch-all}
Under the unitary Hodge-spanning input of Theorem~\ref{thm:arith-all},
for every $1\le r\le p$ the complete arithmetic special cycle series
of the compact unitary Shimura variety above is smoothly Hermitian
Hilbert modular in genus $r$, with the finite arithmetic-class and
smooth form-valued description of Theorem~\ref{thm:unitary-arch-stable}.
\end{theorem}

\begin{proof}
Adjoin a sufficiently large totally positive definite Hermitian space
$W$ to enter the range of Theorem~\ref{thm:unitary-arch-stable}.
Use compatible splittings of the Weil representations under orthogonal
direct sum, so that the scalar weights add. The estimate of
Lemma~\ref{lem:negative-green-decay} applies to CM tuples with
Hermitian Gram matrices. Indeed the characteristic polynomial of such
a matrix has coefficients in $F$, since conjugation gives its
transpose. All of its archimedean eigenvalues are real. The product
formula thus supplies the same polynomial lower bound for the magnitude
of each nonzero eigenvalue, and the positive-definite majorant identity
is Garc\'ia--Sankaran (2.3.4)--(2.3.5) in the common normalization.
Their Green integral for a unitary tuple with empty zero locus is the
same Hermitian-line superconnection integral, including singular tuples
(Section~4.4, Definition~4.4.2). Thus the non-semidefinite terms and
all their derivatives converge normally as in the orthogonal case.

Apply Proposition~\ref{prop:hermitian-green-restriction} in place
of the orthogonal pullback identity in Proposition~\ref{prop:arith-theta-removal}.
The real translation space is now the product of the Hermitian matrix
spaces. Its Fourier exponents lie in a lattice. A bounded-trace box
in the positive semidefinite cone is compact, so all the semidefinite
convolutions used there are locally finite. The positive Hermitian
theta series of $(mL_W)^r$ again tends to $1$ in the absolute Fourier
norm uniformly on each compact imaginary tube, and its convergent
inverse there has semidefinite support. Consequently division
recovers the residual coefficients in every genus. On the full
canonical models finite level change and normalized finite pushforward
return the result to the prescribed level. The transformation law
follows by cancellation of a nonzero positive definite unitary theta
series, and restriction to a connected component gives the asserted
result for $X$.
\end{proof}

\section{All infinite places of the reflex field}
\label{sec:simultaneous-infinity}

\begin{theorem}[Simultaneous archimedean components]\label{thm:all-infinity}
Under the same cohomology-spanning inputs, for the full canonical model over the reflex field in either arithmetic
case of Theorem~\ref{thm:arith-all}, the Garc\'ia--Sankaran generating
series is smoothly modular in the complexification of the generic-fibre
arithmetic Chow group with Green currents at all infinite places.
Its algebraic coefficient is common to all embeddings.
Its Green data have the signed conjugation convention of
Section~\ref{sec:arith-core}.
\end{theorem}
The algebraic and analytic ingredients in the simultaneous
pullback are recorded below. Restricting the resulting Fourier
identities after base change gives the corresponding statement
on a defined connected component.

\begin{proof}[Proof of Theorem~\ref{thm:all-infinity}]
For a canonical model in the stable range, apply
Lemma~\ref{lem:simultaneous-infinity-regulator} with all
embeddings. The hypotheses hold on each connected
component of the standard unitary or special orthogonal
quotient, since the companion at each embedding has the
same dimension and signature pattern. For orthogonal spin levels one takes the pullback of the
stable series from the special orthogonal quotient as above. This is one morphism of canonical models and restricts to the corresponding
finite map on every complex fibre. No Hodge spanning statement is
needed on a further central covering. The geometric series uses its common class over
the reflex field. The curvature is the tuple of Kudla--Millson theta
forms on these companions, with the same finite Weil type and weight because the finite spaces are identified isometrically and the form at the
noncompact infinite place is replaced by the Kudla--Millson Schwartz
form of that weight while at the other places it is the Gaussian.
Choose the smooth right inverse on the direct sum of all fibres and
average it with conjugation. The joint-injectivity and modular
construction now hold for all places together.

For passage to lower dimension, the pullback identity
must hold in the simultaneous arithmetic group. Use
Lemma~\ref{lem:compatible-companions} for the morphism associated
to \(V_0\subset V_0\perp W\).

At a fixed coefficient the complementary empty-cycle terms give
a simultaneous smooth tuple by
Lemma~\ref{lem:negative-green-decay}. For the remaining
finitely many \(y\), the basis splitting of \(T-T(y)\)
is made over the ground field of the vector space. Specialization of the algebraic
cycle is the actual cycle on the rational normal bundle obtained by
intersecting the pullback of the smaller regular cycle with the
fibrewise linear hyperplanes $Q_j=0$ of those rational normal
directions. The equality is an equality of cycles over the reflex field:
the normal equations and the smaller cycle are over that
field, and equality of cycles is detected by extension to a
complex fibre. On all other fibres these very
same equations are the conjugates of $Q_j$, by the compatible standard
bundle description. Thus the replacement of their proper intersection
by the tautological arithmetic Chern class uses the \emph{same}
algebraic sections $Q_j$ and the tuple of their metrized Green
functions $(-\log\|Q_j\|_\sigma^2)_\sigma$. Any rational equivalence
in this replacement is given by the common rational ratios of those
sections, independently of the embeddings. The matrices factoring the
positive definite imaginary parts can differ at the infinite places. Permutations and shears of the resulting analytic linear equations
preserve the star-product class, and their scalings contribute just
\[
          a\bigl((-\log|\det B_\sigma|^2\,
                    \Omega_{0,\sigma}^{b-1})_\sigma\bigr).
\]
The scalar tuple is conjugation-compatible. For a general such tuple
$(c_\sigma)$, weak approximation on $E$ expresses it as a finite real
linear combination of $(\log|\sigma u|^2)_\sigma$, $u\in E^\times$.
Consequently $a((c_\sigma)_\sigma)=0$ by global constant principal
relations, and its product with $\widehat\omega_0^{b-1}$ vanishes.
For fixed $y,Y$ the determinant shift at an embedding is independent of the connected component. The same reasoning applies to the constant metric normalization and the singular-index corrections after intersecting the constant-function relation on the relevant cycle with the cotautological powers. All other
differences in Howard's specialization calculation or the Hermitian
version are explicitly sums of $\partial A_\sigma+\bar\partial
B_\sigma$ at the level of currents. Taking the finite direct sum and averaging gives a conjugation-compatible exact tuple. Lemma~\ref{lem:all-place-specialization} now turns the
common specialized class into the simultaneous pullback
identity. This argument applies to the orthogonal calculation
of \cite[\S4.5]{Howard} and to the unitary calculation of
Proposition~\ref{prop:hermitian-green-restriction}.

Finally apply the same theta-division proof using the finite-dimensional
simultaneous residual space and the finite tuple of smooth Green
forms. All positive definite theta factors are the same because $W$
and the variable on the Hilbert modular domain are fixed. The
archimedean singular support and Gaussian estimates are checked on
each fibre and there are only finitely many fibres. This gives the
complete smooth generating series in the generic-fibre arithmetic
Chow group of the specified canonical model. The proof uses the
freedom to take constants in the number field, where arbitrary elements may enter a principal relation without a finite-place divisor.
\end{proof}

\begin{corollary}[Orthogonal genera one and two]\label{cor:arith-two-generic}
The orthogonal assertion of Theorem~\ref{thm:arith-all} in
genera \(1\) and \(2\) holds without the stable-range
endoscopic input, for \(g\leq p\) and \([F:\mathbb Q]>1\).
\end{corollary}
\begin{proof}
For \(g=1\), the harmonic classes of bidegree \((0,0)\)
come from the geometric components. For \(g=2\) one may enlarge
the dimension to \(P\geq5\). On each connected orthogonal
quotient in that dimension, Matsushima's formula and the
cohomological parabolics for \(\operatorname{SO}_0(P,2)\)
show that \(H^2\) has type \((1,1)\). In the notation of
\cite[Propositions~9.1--9.2 and Corollaries~9.3--9.4]{Kudla},
the parabolics with \(s=0\) contribute diagonal types,
while those with \(s=1\) have first possible degree
\(R_++R_-\ge\lceil P/2\rceil>2\).
The Lefschetz \((1,1)\) theorem supplies the geometric cycle
span at each embedding. Apply
Lemma~\ref{lem:simultaneous-infinity-regulator} and
Proposition~\ref{prop:arith-base} on the enlarged canonical
model, followed by the simultaneous pullback and division
argument above.
\end{proof}

\section{Arithmetic products for arbitrary indices}\label{sec:arith-products}

Let $X$ have dimension $p$ in one of the projective orthogonal or
unitary settings above, with $[F:\mathbb Q]>1$. Let \(k=F\) in the orthogonal case and \(k=K\) in the
unitary case. Write \(^{*}\) for transpose or conjugate
transpose, respectively. The coefficient convention is
the one from Section~\ref{sec:arith-core}, also in degree
\(p+1\). Howard asks for a product
formula in \cite[Remark~1.1.2]{Howard}. The proper-intersection
formula of \cite[Theorem~4.10]{GarciaSankaran} starts with nonsingular
diagonal blocks and proper intersection. The same two restrictions appear
in \cite[Proposition~9.1.5]{XuanyouLi}. Howard's formula for the
zero matrix is \cite[Proposition~4.3.5]{Howard}.
Du treats arbitrary integral pairs of indices in the
arithmetic theta product on \(X_0(N)\) \cite{DuProducts}.
Here we enforce proper intersection on a larger Shimura
variety by the support of an auxiliary finite Schwartz function.

\begin{maintheorem}[Generic-fibre arithmetic product]\label{thm:arith-products}
Let $r_1,r_2\ge1$ satisfy $r=r_1+r_2\le p+1$. For finite tests
$\varphi_i$ invariant under the chosen level, any symmetric or
Hermitian indices $T_i$, and positive definite imaginary parts $Y_i$,
one has
\[
 \widehat C_{r_1}(T_1,Y_1,\varphi_1)\cdot
 \widehat C_{r_2}(T_2,Y_2,\varphi_2)
  = \sum_{B\in M_{r_1,r_2}(k)}
       \widehat C_{r}\!\left(
          \begin{pmatrix}T_1&B\\B^*&T_2\end{pmatrix},
          \operatorname{diag}(Y_1,Y_2),\varphi_1\otimes\varphi_2\right).
\]
On the right the nonzero totally semidefinite terms form a finite
sum. The other terms are represented by an absolutely convergent
series of smooth Green forms. The statement holds for the
complex-cycle and complex-current conventions at one embedding and
for the full model with simultaneous archimedean data. For integral
tests on the full canonical orthogonal model it also holds in
Howard's original rational arithmetic Chow group, with its signed
real Green currents at the specified real embedding, metric normalization,
and singular determinant terms. The range includes top arithmetic
codimension and improper intersections.
\end{maintheorem}

\begin{proof}
Set $r=r_1+r_2$. Choose a totally positive definite space $W$ of
dimension $r$ and a full lattice $L_W$ in it. Choose a rational basis
$u=(u^{(1)},u^{(2)})$ in $L_W$, where $u^{(i)}$ has $r_i$ columns,
and multiply the basis by a common integer large enough that
\[
                         S_i=T_i+T(u^{(i)})
\]
are totally positive definite. At a finite place away from finitely
many primes the basis remains independent modulo the maximal ideal. Fix the rational prime $\ell$ below such a place. Let \(m\) be a sufficiently large power of \(\ell\).
Use auxiliary tests \(\psi_i\) given by the characteristic
functions of \(u^{(i)}+(m\widehat L_W)^{r_i}\).
These conditions have two roles. At the selected finite place
they force independence of the combined upper tuple. On the
rational lattice \(W(k)^{r_i}\) they separate the distinguished
tuple \(u^{(i)}\) from all other tuples by distance of order \(m\). On the larger
space $V'=V\perp W$, choose a common compatible neat level fixing
$\varphi_i\otimes\psi_i$. The larger space is still anisotropic
because it is definite at another real place.

On each uniformizing chart of the ambient variety the two tuples,
after applying the inverse of the chart's finite adelic representative,
have combined $W$-projections congruent to the $r$ independent
columns of $u$ at the chosen place. Therefore the full tuple is
linearly independent. Its Gram matrix is nonsingular since a radical would give a nonzero rational isotropic vector in the anisotropic
ambient space. Whenever the two orthogonality loci meet, their
combined equations are consequently independent along their intersection.
Thus the two cycles at $S_1,S_2$ meet properly, with the conclusion
valid for every pair in their supports and for every chart. Proper
intersection of the algebraic cycles gives the sum over off-diagonal
blocks with the multiplicities of the common tuple orbits.
Garc\'ia--Sankaran \cite[Theorem~4.10]{GarciaSankaran} supply
the same identity for the Green currents modulo
$\operatorname{im}\partial+\operatorname{im}\bar\partial$.
It applies to the normalized Howard classes since all represented
ambient indices involved are nonsingular.

Pull the identity back to the smaller Shimura variety.
The upper diagonal coefficients are at \(S_i\).
If a completed index is denoted by \(S\), its lower index
at the tuple \(y=(y_1,y_2)\) is \(S-T(y)\).
In particular the diagonal blocks after pullback are
\(S_i-T(y_i)\), the same indices as in the two individual
lower factors. For the two
factors and for the semidefinite terms on the right, apply \cite[Theorem~4.4.2 and Corollary~4.4.3]{Howard} in the orthogonal
case, and Proposition~\ref{prop:hermitian-green-restriction} in the unitary
case. For ambient non-semidefinite terms, the cycle is
empty and restriction of the smooth Koszul Green form simply replaces
the ambient tuple $x_i+y_i$ by $x_i$, using a block diagonal imaginary part. This gives an equality summed over pairs
\[
   y_i\in u^{(i)}+(m L_W)^{r_i},\qquad T(x_i)=S_i-T(y_i).
\]
The two sides at $(y_1,y_2)=(u^{(1)},u^{(2)})$ are the desired lower
product and its desired lower sum over completed matrices because, as the upper off-diagonal block varies, subtracting the fixed off-diagonal block
of $T(u)$ is a bijection of the indexing matrix space. If a lower
level has been decreased, all the lower coefficients with tests
$\varphi_i$ are pulled back from the prescribed level, as are their
products. Normalized finite pushforward therefore recovers their
identity over $\mathbb Q$ at that level.

We now give explicit \(\partial\)- and
\(\bar\partial\)-primitives for the difference at every other
lower pair, and prove that their sums converge. For $m$ sufficiently large, every
$y_i\ne u^{(i)}$ in the indicated coset has $S_i-T(y_i)$ outside the totally semidefinite cone because positive semidefiniteness would bound $y_i$
at every infinite place, whereas its distance in the Minkowski lattice
from $u^{(i)}$ is at least a positive constant times $m$. Thus its
lower arithmetic class has zero cycle and its unmodified Green current
is a smooth form. First treat the pairs with \(y_1\ne u^{(1)}\), then
interchange the factors for the remaining exceptional pairs. A combined lower
index in the present case is also non-semidefinite.

Fix tuples as above on a relatively compact domain chart and abbreviate
$\omega_i(t)=\varphi^\circ_{\mathrm{KM}}(\sqrt t\,x_i A_i)$ and
$\nu_i(t)=\nu^\circ(\sqrt t\,x_i A_i)_{[2r_i-2]}$, where $A_i$ is
the factor of the distinguished component of $Y_i$. Here $\omega_i$
is its degree-$2r_i$ component. The transgression and direct-sum
identities of \cite[(1.1.9) and Propositions~2.4.4--2.4.5]{GarciaSankaran} give
\[
 dd^c\nu_i(t)=-t\partial_t\omega_i(t),\qquad
 \nu_{12}(t)=\nu_1(t)\omega_2(t)+\omega_1(t)\nu_2(t).
\]
Write $H_2(t)=\int_1^t\nu_2(v)\,dv/v$. Since the zero locus of the
first tuple is empty, its Green form is
$g_1=\int_1^\infty\nu_1(t)\,dt/t$, and the analogous unregularized
integral $g_{12}$ is valid for the combined tuple, including when
its Gram matrix is singular. Subtracting the smooth form
$g_1\wedge\omega_2(1)$ from the combined Green integral yields
\[
  \int_1^\infty\bigl(-\nu_1(t)dd^c H_2(t)
                      +\omega_1(t)\nu_2(t)\bigr)\frac{dt}{t}.
\]
Write \(dd^c=c_0\partial\bar\partial\) with the constant
\(c_0\) of the chosen normalization. The degree of \(\nu_1\)
is even, and the identity
\begin{align*}
 \nu_1 dd^cH_2-(dd^c\nu_1)H_2
 =c_0\bigl\{\partial(\nu_1\bar\partial H_2)
          +\bar\partial((\partial\nu_1)H_2)\bigr\}
\end{align*}
holds with wedge products understood. After removing these
two explicit derivatives the integrand is
\[
      \partial_t\omega_1(t)\,H_2(t)
      +\omega_1(t)\partial_tH_2(t)
      =\partial_t\bigl(\omega_1(t)H_2(t)\bigr).
\]
Its lower endpoint is zero since \(H_2(1)=0\).
The upper endpoint is zero since \(\omega_1(t)\) decays
exponentially and \(H_2(t)\) has polynomial growth.
Because $a(g_1)\cdot c=a(g_1\wedge\operatorname{curv}c)$ for any
arithmetic class $c$, this is exactly the lower product identity for
the complementary pairs, without any regularity assumption on the
second tuple.

Here are uniform estimates justifying the summation of those explicit
primitives. For a pair of tuples of nonzero Schwartz weight let $h_i$ be the squared
norm of the Koszul section of $x_iA_i$, and use the Minkowski norm
over all places. On compact sets of the domain and of the indicated
positive definite $Y_i$, the positive-definite majorant identity and
$T(x_i)+T(y_i)=S_i$ give
\[
           h_i\ \ge\ c(\|x_i\|^2+\|y_i\|^2)-C.
\]
Indeed the sum of $h_i$ and the fixed trace
$\sum_\sigma\operatorname{tr}((S_i)_\sigma(Y_i)_\sigma)$
is the sum of the positive definite majorant of $x_i$ and the totally
positive norm of $y_i$. In particular $h_1\ge1$ for every exceptional
pair of the first kind if $m$ is chosen large enough. The terms of the
primitives are integrals on $1\le v\le t$ of forms bounded by a
polynomial in $t,v,\|x_1\|,\|x_2\|$ times
$e^{-2\pi t h_1-2\pi v h_2}$. This follows from the explicit
Hermitian-line formulas, and remains true after any fixed number of
derivatives on compact charts. Remove a fixed factor
$e^{-c'(h_1+h_2)}$ and use $h_1\ge1$, $v\le t$, to bound the remaining
double integral. The resulting polynomial times joint Minkowski
Gaussian is summable over all $x_i,y_i$ in the fixed fractional
lattices. The boundary term at infinity has the same domination and
tends to zero. These estimates also justify termwise pullback of the
smooth tails and all rearrangements of off-diagonal blocks. For
$(y_1,y_2)=u$ the lower non-semidefinite block tail is normally
convergent by Lemma~\ref{lem:negative-green-decay}, and its totally semidefinite part is finite by the diagonal-block Gram inequalities.
Although the individual forms are indexed by tuples, the
weighted sums of the primitives are invariant under the
chart groups: those groups permute the weighted tuples
and preserve the fixed \(y\). They therefore descend.
After summing their \(\partial\)- and \(\bar\partial\)-images,
only the distinguished pair remains. For rational arithmetic
coefficients these are genuine exact-current relations and
all algebraic operations retain the normalized Howard
classes, including the metric and determinant terms.

For the full model with all archimedean places, the upper proper
intersection gives the common algebraic cycle, and the signed tuple
of Green relations is the direct sum of the proper-intersection
identities, averaged under signed conjugation. Apply the simultaneous
lower pullback established in the proof of
Theorem~\ref{thm:all-infinity}. The auxiliary $W$, the congruences
determining $u$ and the common cycles on the normal bundles are
compatible at all embeddings as proved there. The complementary
transgressions above are summed at each of the finitely many places
and their signed average is an exact tuple with zero cycle. Thus
the same identity holds in the simultaneous complex-coefficient group.
For spin level pull back the identity under the finite map to the
special orthogonal quotient with the image level. The pullback respects
arithmetic products and carries every weighted coefficient to the one
with the same test on the spin model. The direct proof of the product
identity uses no stable-range Hodge theorem or modularity of the full
generating series.
\end{proof}

\begin{remark}
In the complex-coefficient simultaneous group on a
projective \(p\)-fold the degree \(p+1\) group is zero.
Indeed \(\zeta\) and \(\omega\) vanish by dimension,
and the harmonic top classes are spanned by classes
of geometric points. Apply
Lemma~\ref{lem:simultaneous-infinity-regulator}.
The rational-coefficient part of Theorem~\ref{thm:arith-products}
in Howard's group uses the exact-current argument above and
retains the top-degree arithmetic terms.
\end{remark}

\section{Codimension two on smooth models over rings of \texorpdfstring{$S$}{S}-integers}
\label{sec:integral-two}

We use all infinite places. The ordinary Chow comparison
below uses the vertical localization argument of
\cite[proof of Theorem~6.3(c)]{ColliotCIME}. For controls on the
kernel before tensoring with \(\mathbb Q\) under complementary
hypotheses, see \cite[Propositions~4.5--4.7]{CharlesPirutka}.
The arithmetic comparison adds the principal relations at
infinity; compare \cite[Chapter~III, Lemma~2]{Soule}. For arithmetic Chow groups over
a ring of $S$-integers, coefficients here mean complex coefficients on
algebraic cycles and on Green currents, modulo the complex span of
principal arithmetic cycles and the usual exact-current relations.

\begin{lemma}\label{lem:vert-two}
Let $E$ be a number field and $\mathcal X$ a smooth projective model
over $R=\mathcal O_E[1/N]$ of $X/E$, where $N>1$. Suppose
$H^2(X_{\mathbb C},\mathbb Q)$ is generated by divisor classes on each
geometric component at one complex embedding. Restriction induces
isomorphisms
\[
 \mathrm{CH}^2(\mathcal X)_{\mathbb Q}\simeq
 \mathrm{CH}^2(X)_{\mathbb Q},\qquad
 \widehat{\mathrm{CH}}^2_{\mathbb C}(\mathcal X)\simeq
 \widehat{\mathrm{CH}}^2_{\mathbb C}(X).
\]
For the first isomorphism one can also take $N=1$ when such a smooth
model exists.
\end{lemma}

\begin{proof}
Base change by one finite extension $E'/E$ over which the components
and finitely many divisors $D_i$ furnishing a geometric cohomology basis
are defined. Such divisors exist over $\overline E$ by the Picard scheme
or by spreading out the divisors in the Hilbert scheme at the chosen
embedding. Let $R'=\mathcal O_{E'}[1/N]$ and $\mathcal X'=
\mathcal X\otimes_R R'$. Each $D_i$ extends as a Cartier divisor on
$\mathcal X'$ since the latter is regular. For a closed point $w$ of
$\operatorname{Spec}R'$ and any $\ell\ne\operatorname{char}\kappa(w)$,
comparison in characteristic zero and smooth proper base change show
that the specializations $c_1(D_i|_{\mathcal X'_{\bar w}})$ form a
basis of $H^2_{\mathrm{\acute et}}(\mathcal X'_{\bar w},
\mathbb Q_\ell(1))$. The Kummer injection on geometric
N\'eron--Severi groups tensored with $\mathbb Q_\ell$ implies that these
divisors span $\mathrm{NS}(\mathcal X'_{\bar w})_\mathbb Q$. As
$\kappa(w)$ is finite, the group of its rational points in the connected
Picard scheme is finite. Consequently the $D_i|_{\mathcal X'_w}$ span
$\mathrm{CH}^1(\mathcal X'_w)_\mathbb Q$. These arguments apply on each component, since the geometrically connected generic components give
geometrically connected fibres by smooth proper base change in degree zero.

In the ordinary localization sequence the kernel in codimension two
is generated by the pushforwards of these fibre divisors. If
$i_w:\mathcal X'_w\to\mathcal X'$ is the inclusion and $\pi$ is the map
to $\operatorname{Spec}R'$, the class
$i_{w,*}(D_i|_{\mathcal X'_w})=D_i\cdot\pi^*[w]$ vanishes rationally
because the ideal class group of $R'$ is finite. Pullback to $R'$
followed by finite pushforward multiplies by $[E':E]$, giving
injectivity over $R$ as well. Closure of cycles gives surjectivity.

For the arithmetic assertion the pure vertical classes form the
kernel of generic restriction, with the same fibre generators.
Indeed a relation for a generic representative is a finite sum of
principal arithmetic divisors of functions on generic subvarieties
and exact currents. Taking the same functions on the closures of
these subvarieties changes only vertical components of the divisors
and has identical Green currents. Subtracting leaves a vertical
cycle with zero current. A rational equivalence internal to a special
fibre also gives an arithmetic relation with zero current. Conversely
any generic arithmetic cycle lifts by closure, since its complex
fibres and the Green equation are unaffected.

We have $([w],0)=0$ in
$\widehat{\mathrm{CH}}^1_{\mathbb C}(\operatorname{Spec}R')$. Indeed
there is $u\in E'{}^\times$ with $\operatorname{div}_{R'}(u)=h[w]$
for some positive $h$. The logarithms of $R'$-units span the entire
real vector space indexed by the infinite places of $E'$. Dirichlet's
unit theorem supplies the product-formula hyperplane from ordinary
units, and any rational prime dividing $N$ supplies a vector outside
that hyperplane. With $\log|\rho u|^2$ at each ordinary embedding,
conjugate entries are paired and the usual real/complex multiplicities
occur in the product-formula hyperplane. A finite real linear
combination of the principal relations for these units cancels the
archimedean vector of $u$. This proves the stated arithmetic vanishing.
Intersect its pullback with any arithmetic lift of the extended $D_i$.
The resulting class is $(i_{w,*}(D_i|_{\mathcal X'_w}),0)$, since the
vertical divisor has empty complex fibre and zero Green current.
Finite flat pullback and proper pushforward again give multiplication
by $[E':E]$, now with the direct sum over all embeddings in the
archimedean pushforward. This proves the second isomorphism.
\end{proof}

\begin{proposition}\label{prop:integral-two}
Let $X$ be the compact orthogonal Shimura variety in the preceding
theorems, with signature $(p,2)$ at one real place and definite at all
others, where $[F:\mathbb Q]>1$ and $p\ge5$. At neat level take a smooth
projective model $\mathcal X$ over $\mathcal O_E[1/N]$, $N>1$, of the
full canonical variety over its reflex field or of a specified component
over its canonical field. The codimension-two geometric series of
integral extensions of the special classes is holomorphically modular.
The full genus-two arithmetic series on $\mathcal X$, with the
Garc\'ia--Sankaran infinite-place Green components, is smoothly modular
in the same weight and finite Weil type as its generic-fibre series.
In particular the assertion holds for horizontal closures of
representatives of the normalized generic coefficients, as well as for
any other lifts with the same generic arithmetic classes.
\end{proposition}

\begin{proof}
For \(p\geq5\), the argument in
Corollary~\ref{cor:arith-two-generic} applies already on the
given variety at every embedding. Hence the ordinary and
curvature series give simultaneous arithmetic modularity
in genus two directly by Proposition~\ref{prop:arith-base}.
For a component over $E$, pull back the full
canonical model to $E$ and restrict at every embedding to the
corresponding open-and-closed component. This operation on the
algebraic cycles and tuple of currents preserves the common arithmetic
relations. Lemma~\ref{lem:vert-two} now transfers the geometric and
simultaneous arithmetic generating series to $\mathcal X$. For the smooth modularity statement, lift the finitely
many fixed arithmetic classes occurring in a modular presentation by the isomorphism and use the same smooth form-valued term on the complex manifolds.

Such a model exists after choosing a projective embedding and removing
the finitely many primes needed for smooth projective spread. The
integer $N$ is fixed once for $X$ and its chosen model, independently
of the Fourier index and the finite test at that level. The conclusion
is a statement in rational ordinary or complex arithmetic Chow groups
on this open arithmetic base.
\end{proof}

\section*{Use of AI}
OpenAI Codex assisted with developing and checking arguments,
reviewing references, and drafting and revising the manuscript.
The attributions for the convergence and Chow-modularity results
and methods in Sections~\ref{sec:families}--\ref{sec:cycles}
apply throughout, including to material prepared with AI assistance.
The author is responsible for the manuscript.

\end{document}